\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=144mm,textheight=218mm,centering,headheight=16pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array,enumitem}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{hyperref}
\definecolor{ink}{RGB}{23,54,86}
\definecolor{greenblue}{RGB}{0,100,91}
\definecolor{highlight}{RGB}{224,242,239}
\hypersetup{pdftitle={Closure of \#P under automatic functions of counts},pdfauthor={},pdfsubject={Computational complexity and automata theory},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=greenblue,urlcolor=greenblue}
\setlist{leftmargin=1.9em,itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\sh}{\#\mathsf P}
\newcommand{\gp}{\mathsf{GapP}}
\newcommand{\gn}{\mathsf{GapP}_{\ge0}}
\newcommand{\up}{\mathsf{UP}}
\newcommand{\cu}{\mathsf{coUP}}
\newcommand{\spp}{\mathsf{SPP}}
\newcommand{\np}{\mathsf{NP}}
\newcommand{\cn}{\mathsf{coNP}}
\newcommand{\pp}{\mathsf{PP}}
\newcommand{\pc}{\mathsf P}
\newcommand{\fp}{\mathsf{FP}}
\newcommand{\ce}{\mathsf C_{=}\mathsf P}
\newcommand{\px}{\oplus\mathsf P}
\newcommand{\modp}{\mathsf{Mod}_p\mathsf P}
\newcommand{\one}{\mathbf 1}

\newcommand{\cl}[1]{\mathcal C(#1)}
\newcommand{\eval}{\operatorname{Eval}}
\newcommand{\tcp}[3]{\operatorname{Comp}_{#1\to #2}(#3)}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\len}{\operatorname{len}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\lcm}{lcm}
\begin{document}

\begin{center}
{\LARGE\bfseries\color{ink} Closure of \(\sh\) under automatic\\[3pt] functions of counts\par}
\end{center}

\begin{abstract}
Fix a finite automaton that reads several integers in parallel in a common base and returns a nonnegative integer. When does applying this function to arbitrary numbers of accepting witnesses always give another \(\sh\) function? We give six necessary and sufficient criteria according to the uniform eventual periods, exceptional values and monotonicity of the function. If even one coordinate has no uniform eventual period, closure is equivalent to \(\pp=\up\). This case includes arrays in which every one-variable section is eventually constant.

In a coordinate without a uniform period we detect zero among all signed shifts of magnitude less than \(2^n\) using \(O(n)\) comparisons with prescribed entries of the array. The addresses have \(O(n)\) digits and can be constructed in deterministic logarithmic space from unary \(n\). For an unbounded nonnegative integer function given by a rational linear representation, polynomial growth in the number of digits suffices for the same closure equivalence. Two evaluations then suffice, using the first word crossing a threshold.

We also classify deterministic and signed outputs, including signed outputs on nonnegative differences of counts. Applications concern division, tests on digit words and lattice points of bounded polyhedra of variable dimension.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose a circuit accepts exactly \(u\) inputs. To count pairs of different accepting inputs one can guess two inputs in increasing order. This constructs the count \(\binom u2\) without knowing \(u\). A superficially simpler operation is to keep one input out of every two. In a fixed ordering that requires recognizing a parity of a prefix count. Closure of \(\sh\) under rounded division by two would already imply \(\px=\spp\) \cite{OHreport,OH,TTW}. Whether one can count the value of a function of \(u\) depends strongly on the function.

We study rules specified by an automaton reading the digits of the counts. This allows arbitrary tests of residues, comparisons of counts, forbidden patterns, and many combinations of these operations. Even for one variable the output need not become periodic. For several variables a distinction arises between periodicity on each line and a single periodicity assertion with quantifiers in the correct order.

For example, consider the array \(h(u,v)=\one[u=v]\). Each row and each column has a constant tail. Nevertheless a machine counting the value of \(h\) on arbitrary counts would verify equality of counts with at most one accepting witness. Guessing the value of a count and verifying equality to the guess then gives \(\pp=\up\). In contrast, the rule
\[
                       k(u,v)=\one[u>0,\ v>0]
\]
only requires \(\np=\up\). The level set consists of a single upper orthant, so a certificate for each positive count proves membership in \(\np\), and setting \(v=1\) recovers a general \(\np\) predicate. The quantifier on the location of the tails distinguishes these examples.

\subsection{The classification}

Write \(\N=\{0,1,\ldots\}\), and fix \(d\ge1\), \(b\ge2\). A \(b\)-automatic map \(h:\N^d\to\N\) is computed by a deterministic finite automaton with a nonnegative integer attached to each state. It reads the digits of the \(d\) arguments simultaneously from most significant to least significant, padding on the left with zeros. Its range is finite. We make the conventions precise in Section~\ref{sec:automatic}.

The assertion \(\cl h\) means that for every tuple of functions \(F_1,\ldots,F_d\in\sh\) on the same binary input space, the function
\[
               x\longmapsto h(F_1(x),\ldots,F_d(x))
\]
belongs to \(\sh\). The automaton is fixed. The assertion quantifies over all tuples, with no restrictions on the correlations between their witnesses.

\begin{definition}\label{def:period}
A \emph{uniform eventual period} of coordinate \(i\) is a positive integer \(m\) such that some \(T\in\N\) satisfies
\begin{equation}\label{eq:uniform}
 h(z+m e_i)=h(z)\qquad\text{for every }z\in\N^d\text{ with }z_i\ge T .
\end{equation}
Here \(e_i\) is the \(i\)-th unit vector. When every coordinate has a uniform eventual period, let \(m_i\) be its least such period and fix a corresponding threshold \(T_i\). Write \(M=\lcm(m_1,\ldots,m_d)\). For \(z\in\N^d\), choose multiples \(k_i\ge0\) of \(m_i\) with \(z_i+k_i\ge T_i\). The \emph{periodic continuation} is
\[
 \pi(z)=h(z_1+k_1,\ldots,z_d+k_d).
\]
\end{definition}

This value is well defined. Two choices can both be increased to their coordinatewise maximum, one coordinate at a time, preserving the value by \eqref{eq:uniform}. The same reasoning shows independence of the thresholds. The function \(\pi\) is periodic in each coordinate from zero. The values of \(h\) outside the simultaneous tail can still require all of \(M\), even when \(\pi\) is constant.

We use the conventional classes of unambiguous acceptance \(\up\), majority acceptance \(\pp\), and nonzero acceptance count modulo a prime \(p\), denoted by \(\modp\). Put
\[
 \mathcal R(M) \quad\Longleftrightarrow\quad
      \modp=\up\quad\text{for each prime }p\mid M.
\]
For \(M=1\) this condition is vacuous. A decrease means \(h(z+e_i)<h(z)\) for some \(z,i\).

\begin{theorem}[Automatic functions of counts]\label{thm:main}
For any fixed \(b\)-automatic map the appropriate row of the following table is necessary and sufficient for \(\cl h\). The first column can be determined effectively from the automaton.
\begin{center}
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}p{.53\linewidth}p{.39\linewidth}@{}}
\toprule
Form of the function & Criterion for closure\\
\midrule
Some coordinate lacks a uniform eventual period & \(\pp=\up\)\\
\(M>1\) and \(h=\pi\) & \(\mathcal R(M)\)\\
\(M>1\) and \(h\ne\pi\) & \(\mathcal R(M)\) and \(\np=\up\)\\
\(M=1\), nonconstant, no decrease & \(\np=\up\)\\
\(M=1\), a decrease & \(\np=\cn=\up\)\\
Constant & Always\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

The table classifies the operation in terms of class equalities. It neither decides those equalities nor assumes any two criteria to be different. Effectivity refers to identifying the row and its prime divisors. Only the first row needs automaticity in the proof of the equivalence. The remaining rows apply to any finite-valued function satisfying the corresponding hypotheses.

The two periodic rows distinguish, for example, parity from parity modified at zero. The latter rule can isolate the zero count on a progression. Giving a different positive weight to each output, or a common positive offset to every output, need not make these problems easier. This is consequential because closure of \(\sh\) under subtraction of a constant with truncation is itself a delicate issue \cite{OH}. We extract the required bits without assuming this operation.

\subsection{The translation problem}

Let \(h(u,y)\) have first coordinate \(u\) and remaining tuple \(y\). A test at \((a,y)\) compares \(h(a+x,y)\) with \(h(a,y)\), where \(x\) is the unknown shift. The reference value is known before the test.

\begin{theorem}[Uniform translation tests]\label{thm:shift}
Suppose \(h(u,y)\) is \(b\)-automatic and the first coordinate has no uniform eventual period. Given \(1^n\), \(n\ge1\), a deterministic logarithmic-space transducer produces \(O(n)\) pairs \((a_i,y_i)\) with \(a_i\ge 2^n\) and \(O(n)\) digits per coordinate. For every integer \(x\) with \(|x|<2^n\),
\begin{equation}\label{eq:tests}
 x=0\quad\Longleftrightarrow\quad
         h(a_i+x,y_i)=h(a_i,y_i)\quad\text{for all }i.
\end{equation}
The list depends on \(n\) and the fixed map alone.
\end{theorem}

We separate shifts one scale at a time. At scale \(B=b^j\), a section of the array is cut into blocks of length \(B\). Grouping \(K\) consecutive blocks gives windows of length \(KB\) for a constant power \(K\) of \(b\). Many distinct windows have to occur somewhere far out in a section, by a factor-complexity argument. At each fixed residue of the starting block modulo \(K\) only a few windows can occur, by alignment with the automaton. A bounded number of tests forces an undetected shift to respect these residue classes in a way that implies an extra factor of \(b\). The combinatorial proof can choose very large representatives. A separate automatic-relation argument supplies short addresses uniformly.

\subsection{Beyond a finite range}

A rational linear representation reads a digit word by multiplying fixed rational matrices between an initial row and a final column. Let \(\len(z)\) denote the length of the shortest simultaneous representation of \(z\), using a single column for zero.

\begin{theorem}[Polynomial growth in the digit length]\label{thm:mat}
Suppose \(h:\N^d\to\N\) is given on shortest words by a fixed rational linear representation and that \(h(z)\le C(1+\len(z))^a\) for constants \(C,a\).
\begin{enumerate}
\item If \(h\) is bounded, it is automatic.
\item If \(h\) is unbounded, \(\cl h\) holds exactly when \(\pp=\up\).
\end{enumerate}
In the second case equality of two counts can be tested by two nonadaptive evaluations of \(h\) on tuples of counts and a deterministic comparison to a known threshold.
\end{theorem}

For example, summing the binary digits of a count, counting occurrences of a fixed nonempty digit word, and counting the length of the shortest representation all have the second criterion. The identity function in one variable also admits a rational linear representation. Its growth is exponential in digit length and closure is unconditional.

\subsection{Other targets and applications}

The same distinctions give classifications for deterministic polynomial-time output and for output that is a difference of two counts. The latter allows exact interpolation at polynomially bounded integer values using a binomial basis. We also treat inputs that can themselves be nonnegative differences. In that setting a single exception to a periodic continuation already suffices for a test of equality of arbitrary counts.

A final group of results applies the criteria to the number of lattice points in a bounded rational polyhedron. They connect digit logic to modular counting, give a uniform division statement, and explain how much error in predictions of prefix counts can be removed. Theorem~\ref{thm:parameters} also treats automatic rules in which some arguments are explicit polynomial-time parameters. There a rule can be monotone in all counted coordinates and still be powerful enough to test majority. The geometric problem keeps the dimension variable. A dimension bound would admit a different approach \cite{Barvinok}.

\section{Related work}

\paragraph{Feasible closure.}
The basic counting model is due to Valiant \cite{Vcheck,Venumeration}. Ogiwara and Hemachandra \cite{OHreport,OH} systematically studied when closure of a function class under one feasible operation implies closure under a much larger family of operations. In their setting the equality \(\pp=\up\) already characterizes closure of \(\sh\) under all polynomial-time arithmetic operations with nonnegative output. This supplies the context for the first row of Theorem~\ref{thm:main}. We include the short proof of the implication we use. Our task is to identify which of the individual digit operations give this criterion, and to describe the exact conditions for those left over.

One line of work examines polynomial functions of counts. Ikenmeyer and Pak \cite{IP} study closure of \(\sh\) under polynomials with arithmetic and geometric constraints, using the binomial basis and oracle results. Their work also illustrates how a nonnegative integer-valued expression can pose problems for counting. We study a different collection of operations. A bounded polynomial on all of \(\N^d\) is constant, whereas a bounded digit rule can extract an arbitrary periodic bit or compare the lengths of two inputs. D\"orfler and Ikenmeyer \cite{DI} determine functional closure properties for counting by finite weighted automata. Here finite automata describe the \emph{outer} function. The machines giving the arguments have the full power of \(\sh\).

Fenner, Fortnow and Kurtz \cite{FFK} developed the theory of gap-definable classes, including the closure of \(\gp\) under binomial coefficients. Thierauf, Toda and Watanabe \cite{TTW} studied closure of signed counts and nonnegative gaps. In particular their Theorem~4.1 and Corollary~4.2 connect division to modular recognition, with the division-by-two result credited to Gupta. Prefix counting used for division below follows this line of work. We give explicit witness constructions to keep track of the additional demand for \(\up\). For modular counting conventions and relationships between counting classes see Beigel and Gill \cite{BG}.

\paragraph{Counting properties.}
For a subset \(S\subseteq\N\), the question whether the number of satisfying inputs of a circuit belongs to \(S\) is a counting property of circuits. Borchert and Stephan \cite{BS} showed hardness for \(\up\) of every nontrivial such property. Hemaspaandra and Rothe \cite{HR} proved stronger hardness results, including hardness for \(\spp\) with constructibility hypotheses on the two sides. Hemaspaandra and Thakur \cite{HT} proved hardness for \(\mathsf{FewP}\) of every nontrivial property, and analyzed the role of the reduction type.

Taking \(h=\one_S\) in our problem asks whether a counting property has an unambiguous verifier. In this special case an automatic \(S\) that fails ultimate periodicity permits a polynomial-time truth-table reduction from equality of two counts. Our reduction uses \(O(n)\) evaluations for counts of witness width below \(n\). For a general finite output alphabet, verification of the \emph{value} is an additional issue. In the monotone case the ability to count need not supply negative certificates for success at a given level. The proof of that row sums unambiguous positive tests.

\paragraph{Numeration and words.}
The automatic sequences of Cobham \cite{Cobham} and the regular sequences of Allouche and Shallit \cite{AS,ASbook} supply two standard models of digit computation. Honkala \cite{Honkala} established decidability of ultimate periodicity for recognizable sets of integers. The logical treatment of base-\(b\) relations in \cite{BHVM,ARS,Shallit} provides a way to express periodicity, to implement projections with padding, and to construct finite automata for properties of sequences. We give the particular constructions needed here. The low factor-complexity argument is a finite-tail version of the Morse--Hedlund argument \cite{MH}. The point of combining it with aligned blocks is to handle the absence of a \emph{uniform} period, including when the obstructing section depends on the cutoff.

For linear representations the use of a basis of suffix columns is standard in rational series \cite{BR}. Boundedness giving a finite automaton is the finite-range principle familiar from regular sequences \cite{AS}. We use the same finite-dimensional representation to find a \emph{first} large output, with a bound on the length and a polynomial search in the numerical threshold. We use only this ordered search on words with nonnegative integer coefficients in the series. No nonnegativity condition is imposed on the individual matrices.

\paragraph{Organization.}
Sections~\ref{sec:counts}--\ref{sec:automatic} develop the two machine models. Sections~\ref{sec:windows}--\ref{sec:short} prove Theorem~\ref{thm:shift}. Sections~\ref{sec:absent}--\ref{sec:exceptions} apply it and complete Theorem~\ref{thm:main}. The linear representation argument is in Section~\ref{sec:matrix}. The classifications with other output classes start in Section~\ref{sec:targets}. The final applications start in Section~\ref{sec:lattice}.

\section{Witness counts and unique verification}\label{sec:counts}

\subsection{Conventions}

A function \(F:\{0,1\}^*\to\N\) belongs to \(\sh\) if there are a polynomial width \(m=m(|x|)\) and a polynomial-time predicate \(A\) with
\begin{equation}\label{eq:count}
       F(x)=\big|\{w\in\{0,1\}^{m}:A(x,w)=1\}\big|.
\end{equation}
The encoding of a computational branch can always be forced to this form. For example, record the binary nondeterministic choices consumed by a bounded machine, with unused trailing bits forced to zero. In a larger witness with a variable amount of auxiliary data we use deterministic length conventions and require zero padding on the unused part. Thus none of our changes of width change the count.

A language belongs to \(\up\) if its indicator belongs to \(\sh\). It belongs to \(\np\) if it tests positivity of a function in \(\sh\). For prime \(p\) it belongs to \(\modp\) if some \(F\in\sh\) satisfies
\[
              x\in L\quad\Longleftrightarrow\quad F(x)\not\equiv0\pmod p.
\]
In particular the case \(p=2\) is \(\px\). The class \(\gp\) consists of differences \(F-G\) of functions in \(\sh\). Write \(\gn\) for the functions in \(\gp\) that are nonnegative on all inputs. The class \(\spp\) consists of the languages with indicator in \(\gp\).

The language classes \(\ce\) and \(\pp\) test equality and strict inequality \(F=G\) and \(F>G\), respectively, for \(F,G\in\sh\). For the second definition take witnesses for both predicates of the same width \(m\). A machine with one further bit chooses between the first predicate and the complement of the second, giving \(F+2^m-G\) successes. This exceeds half the total exactly when \(F>G\). Conversely a strict majority can be compared to the count \(2^{m-1}\) with \(m\ge1\).

\begin{lemma}[Arithmetic with witnesses]\label{lem:arithmetic}
The following operations preserve \(\sh\).
\begin{enumerate}
\item Polynomial-time substitution in the instance and formation of nonnegative polynomial-time computable integers in binary.
\item Disjoint sums and products over polynomially many indices from uniform predicates. A sum can also range over all strings of polynomial length.
\item Formation of \(\binom{F}{j}\) for nonnegative \(j=j(x)\) polynomial-time computable and polynomially bounded in value.
\item Replacement of \(F\) by \(2^n-F\) when \(n=n(x)\) is a polynomial-time computable polynomial bound on its witness width.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first item guess an index in a fixed binary width and compare it to the computed value. In particular zero has no successful index. Substitution only changes the width bound. For a sum include the index as a tag, and for a product use the tuple of witnesses in the prescribed index order. For the third item use a strictly increasing list of \(j\) witnesses in lexicographic order. Each subset contributes one list, including the empty list for \(j=0\). For the last item extend the predicate to width \(n\), accepting only with zero padding. Negate the whole padded predicate. Strings with incorrect padding then count among the rejections of the original predicate as required.
\end{proof}

The final item uses the whole witness space. It does not supply general subtraction. In particular, when two counts have a known common width \(m\), we shall often choose \(n=m+1\) and use
\[
     R=2^n,\qquad F,G<R,\qquad (a-R)+F+(R-G)=a+F-G
\]
for a known address \(a\ge R\). Each summand on the left has a counting interpretation.

\subsection{Two-sided unique certificates}

A polynomial-length reply \(v(x)\) has a \emph{unique certificate for its value} if a polynomial-time verifier on input \(x\) accepts exactly one pair \((v,w)\) and that pair has \(v=v(x)\). In particular, a bit has this property exactly when its language is in \(\up\cap\cu\). We distinguish the unique verification of a bit being one from the verification of its value on every input.

\begin{lemma}[Substitution of replies]\label{lem:transcript}
Suppose a deterministic polynomial-time procedure makes polynomially many adaptive requests to a fixed finite list of reply functions, each with unique certificates for its value. Then the procedure's output has a unique certificate for its value. If that output is a nonnegative binary integer, it also belongs to \(\sh\).
\end{lemma}

\begin{proof}
Guess each reply with its certificate when requested. The first reply is forced. Induction forces the next request and the unique pair answering it. Check the final output against the proposed value. The polynomial bound includes the lengths of the requests, hence also those of the certificates. A deterministic upper bound on the number of calls allows unused slots to be filled in only one way. For the counting assertion, append one guessed index strictly below the certified output.
\end{proof}

\begin{lemma}[Equality and arbitrary operations]\label{lem:equal}
Suppose \(\{x:F(x)=G(x)\}\in\up\) for all \(F,G\in\sh\). Then \(\pp=\up\). Conversely if \(\pp=\up\), every count has a unique certificate for its exact binary value, and \(\cl h\) holds for every fixed polynomial-time map \(h:\N^d\to\N\) on binary integers.
\end{lemma}

\begin{proof}
Given \(F\) with width \(m\), test the language of pairs \((x,t)\) with \(F(x)=t\), where \(t\) uses \(m+1\) bits, rejecting malformed encodings. By Lemma~\ref{lem:arithmetic} this is equality of two counts on valid pairs, and validity is a deterministic check. Under the hypothesis, guess \(t\) and verify equality by its unambiguous machine. Only the true value survives, with a unique certificate. Do this for two counts and compare them to obtain \(\pp\subseteq\up\). The reverse inclusion follows by comparing a Boolean count with zero.

Conversely, the polynomial
\[
               1-(F-G)^2=(1+2FG)-(F^2+G^2)
\]
is strictly positive exactly at equality. Thus every equality test lies in \(\pp\) and under the collapse in \(\up\). The first argument now gives unique certificates for the tuple of values. Apply \(h\) and Lemma~\ref{lem:transcript}.
\end{proof}

\subsection{What finite outputs allow}

\begin{lemma}[Extremal values]\label{lem:largest}
If \(F\in\sh\) is bounded above by a known polynomial-time computable and polynomially bounded \(k(x)\), then the language \(F(x)=k(x)\) belongs to \(\up\).
\end{lemma}

\begin{proof}
Guess exactly \(k(x)\) distinct successful witnesses sorted in increasing order. If there are fewer, the test fails. At equality every witness must be used, giving exactly one list.
\end{proof}

\begin{lemma}[One decrease]\label{lem:decrease}
If \(\cl h\) holds and \(h(z)>h(z+e_i)\) for some fixed \(z,i\), then \(\up=\cu\).
\end{lemma}

\begin{proof}
For \(L\in\up\), apply \(h\) to the tuple \(z+\one_L(x)e_i\). The resulting count has largest possible value \(h(z)\) exactly on the complement of \(L\). Use Lemma~\ref{lem:largest}. This gives closure under complementation in \(\up\).
\end{proof}

\begin{lemma}[Fixed bound]\label{lem:small}
If \(\up=\cu\), every count bounded by a fixed constant \(K\) has a unique certificate for its value.
\end{lemma}

\begin{proof}
The test for equality to \(K\) is in \(\up\). Suppose equality tests for \(K,K-1,\ldots,t+1\) are in \(\up\). Use the negative tests for these equalities in order to certify that the count is at most \(t\). Now guess \(t\) strictly increasing successful witnesses. If this verification succeeds, the list is complete and unique. Thus equality to \(t\) is in \(\up\). Descend to zero. Guessing the reported value and checking its equality test gives a unique pair.
\end{proof}

The bound in Lemma~\ref{lem:small} is a constant. Its proof uses the complement assumption a fixed number of times and gives no uniform construction from a growing number of applications of that assumption. The polynomially growing outputs in Theorem~\ref{thm:mat} require a different argument.

\section{Automatic relations and periods}\label{sec:automatic}

\subsection{Words and padding}

Let \(\Sigma_b=\{0,\ldots,b-1\}\) and \(\Sigma=\Sigma_b^d\). An input word consists of a positive number of columns from \(\Sigma\). Each row is evaluated in base \(b\), with the most significant digit on the left. Write \(\boldsymbol 0\) for the zero column. A word is \emph{canonical} if its first column is nonzero or it is the singleton zero column. Each tuple \(z\in\N^d\) has exactly one canonical word.

An automaton with output consists of a finite set \(Q\), an initial state, one deterministic transition for each pair of a state and an input column, and an output function \(Q\to\N\). If only canonical words were specified we can add an initial waiting state. It consumes zero columns until the first nonzero column, then simulates the given automaton starting with that column. The output on the waiting state is the given output on the canonical zero word. Thus arbitrary common leading zero columns can be allowed.

A relation on \(k\) natural numbers is \(b\)-recognizable if their simultaneous padded representations form a regular language. We shall use the following elementary part of the logic of automatic structures \cite{BHVM,ARS,Shallit}.

\begin{lemma}[Digit relations]\label{lem:logic}
The relations \(x+y=z,\ x<y,\ x=c\) for fixed \(c\), and \(h(z)=h(z')\) for a fixed automatic map \(h\) are recognizable. Recognizable relations are effectively closed under Boolean operations and first-order quantification over \(\N\).
\end{lemma}

\begin{proof}
Reading the columns in reverse order, addition is checked by a single carry bit and a final test for no overflow. Reversing the resulting regular language yields recognition in the stipulated order. For comparison, remember the first difference. Constants have fixed canonical words and can be padded by zeros. Equality of outputs uses two copies of the automaton. Common columns of zeros do not affect either output.

Finite products, determinization and complementation relative to the nonempty words give the Boolean operations. For an existential quantifier first project away the track for the witness. This produces an automaton that guesses the missing digits. A witness might need more digits than the given representation of the free tuple. Allow the automaton first to follow any number of transitions on zero columns in the free tracks, guessing the quantified digits there too. The resulting set of possible initial states is computed by finite reachability. The free tuple has not changed. Conversely any accepting computation supplies an actual witness. This proves closure under existential quantification and, by complements, universal quantification. A closed formula can be decided by keeping one unused free variable set to zero.
\end{proof}

Multiplication by a fixed natural number follows by repeated addition. The only divisibility relation with a variable modulus needed in the shift argument has a very particular form.

\begin{lemma}\label{lem:bpower}
The conditions \(B\in\{b^j:j\ge0\}\) and \(B\mid z\) together form a recognizable relation. The same holds with \(bB\mid z\) in place of \(B\mid z\).
\end{lemma}

\begin{proof}
The \(B\) track has a single nonzero digit, a one. For divisibility by \(B\) check that the digits of \(z\) strictly following this one all vanish. For \(bB\) also require a zero in its column.
\end{proof}

\subsection{Determining the row}

\begin{proposition}\label{prop:effective}
For a fixed input automaton one can determine the applicable row of Theorem~\ref{thm:main}. When every coordinate has a period one can compute the least uniform eventual periods, corresponding thresholds and a finite table determining all values of the map.
\end{proposition}

\begin{proof}
For each \(i\) the sentence
\[
 \exists m>0\ \exists T\ \forall z\,
   \big(z_i\ge T\ \Longrightarrow\ h(z+m e_i)=h(z)\big)
\]
uses only the operations of Lemma~\ref{lem:logic}. Addition of the variable \(m\) in the specified coordinate is sufficient. If the sentence holds, find the least period by checking the existential threshold assertion for \(m=1,2,\ldots\). Then find a threshold by the same procedure.

Define
\[
 r_i(t)=
 \begin{cases}
 t,&t<T_i,\\
 T_i+((t-T_i)\bmod m_i),&t\ge T_i .
 \end{cases}
\]
Here residues have representatives from zero through \(m_i-1\). By successive use of \eqref{eq:uniform},
\begin{equation}\label{eq:reps}
          h(z)=h\big(r_1(z_1),\ldots,r_d(z_d)\big).
\end{equation}
Evaluate the automaton on the finite box \(0\le z_i<T_i+m_i\). For the continuation \(\pi\), always take a representative in \([T_i,T_i+m_i)\) of the required residue. Comparing both evaluations on the box suffices to decide \(h=\pi\). Constancy and existence of a decrease are decidable by Lemma~\ref{lem:logic}, since comparisons of two outputs are finite tables. The list of prime divisors of \(M\) is obtained by ordinary trial division.
\end{proof}

The decision procedure can be expensive as a function of the automaton. All the polynomial-time statements for counts use the automaton as a fixed parameter.

\begin{example}[A period on a face]\label{ex:face}
Consider
\[
           h(u,v)=
           \begin{cases}
              u\bmod 6,&v=0,\\
              0,&v>0 .
           \end{cases}
\]
Every base permits a remainder automaton, using \(r\mapsto(br+c)\bmod 6\) on the next digit \(c\). Here \(m_1=6\), \(m_2=1\) and \(\pi=0\). Reading only the period of the simultaneous tail would omit the conditions at both 2 and 3. They are present because the substitution \(v=0\) is available to every counting machine.
\end{example}

\subsection{Monotonicity and tails}

\begin{lemma}\label{lem:dickson}
Suppose \(h:\N^d\to\N\) has finite range and no decrease. Then every coordinate has uniform eventual period one. Each upper level set is a finite union of upper orthants.
\end{lemma}

\begin{proof}
For each \(j\) the set \(S_j=\{z:h(z)\ge j\}\) is upward closed in the product order. Every member dominates a minimal element, by descending in its finite lower box. The minimal elements form an antichain. Dickson's lemma \cite{Dickson} says it is finite. Indeed, in an infinite sequence of natural numbers either some value repeats infinitely often, or we can select an infinite strictly increasing subsequence. Apply this successively in all \(d\) coordinates of any infinite sequence of distinct proposed minimal elements. The result contains a comparable pair, a contradiction.

Thus \(S_j\) is a finite union of translates of \(\N^d\), one at each minimal element. For \(1\le j\le\max h\) take the largest \(i\)-th coordinate of any of these corners, or zero if there are none. Beyond that threshold incrementing the \(i\)-th coordinate leaves membership unchanged at every level, and hence leaves \(h\) unchanged.
\end{proof}

In particular absence of a uniform period in any coordinate forces a decrease somewhere, possibly in a different coordinate. This observation allows us to pass from a bounded count to a certificate for its value.

\section{Windows at a fixed scale}\label{sec:windows}

We prove the combinatorial part of Theorem~\ref{thm:shift}. In this section \(h(u,y)\) has no uniform eventual period in \(u\), and the padded automaton has \(q\) states. Take a power \(K=b^\ell\), \(\ell\ge1\), such that
\begin{equation}\label{eq:composite}
                   g\mid K,\quad b\nmid g
               \quad\Longrightarrow\quad q^2g\le K
               \qquad(g\ge1).
\end{equation}
For example, choose \(2^\ell\ge q^2\). For a divisor \(g\) as in \eqref{eq:composite}, some prime \(p\mid b\) has exponent in \(g\) at most \(v_p(b)-1\). Consequently \(K/g\) is divisible by \(p^{(\ell-1)v_p(b)+1}\), which is at least \(2^\ell\).

Fix the block size \(B=b^j\) for any \(j\ge0\). With \(y\) fixed temporarily put
\[
 W(i)=\big(h(iB+t,y)\big)_{0\le t<B},\qquad
 V(i)=W(i)W(i+1)\cdots W(i+K-1).
\]
We regard \(V(i)\) either as a word of length \(K\) in the block alphabet or a word of length \(KB\) in the output alphabet. In particular equality in one description is equality in the other.

\begin{lemma}[Alignment]\label{lem:aligned}
At starts \(i\) divisible by \(K\) there are at most \(q\) distinct windows \(V(i)\). In each fixed residue class of \(i\) modulo \(K\) there are at most \(q^2\).
\end{lemma}

\begin{proof}
When \(K\mid i\), the interval from \(iB\) to \(iB+KB-1\) is aligned at a multiple of \(b^{j+\ell}\). In that interval the high digits of the first argument are fixed, and its last \(j+\ell\) digits run through all strings of that length in lexicographic order. The suffixes on the other tracks are fixed by \(y\). Hence the state just before this suffix determines the entire window. Use a common sufficient length when comparing any finite collection of starts, with padding also on the \(y\) tracks. This bounds every such collection by \(q\) distinct aligned windows.

For \(i=mK+r\), \(0\le r<K\), take the last \(K-r\) blocks of \(V(mK)\) and the first \(r\) blocks of \(V((m+1)K)\). The ordered pair of aligned windows and the prescribed \(r\) determine \(V(i)\).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.71cm,y=.92cm,font=\small]
\fill[highlight] (3,0) rectangle (11,.8);
\foreach \i in {0,...,15}{
  \draw[ink] (\i,0) rectangle ++(1,.8);
}
\foreach \i in {0,8,16}{\draw[ink,thick] (\i,-.06)--(\i,.94);}
\draw[ink] (0,1)--(0,1.15)--(8,1.15)--(8,1);
\draw[ink] (8,1.15)--(16,1.15)--(16,1);
\node at (4,1.48) {\(V(8m)\)};
\node at (12,1.48) {\(V(8m+8)\)};
\draw[greenblue,thick] (3,-.1)--(3,-.29)--(11,-.29)--(11,-.1);
\node[greenblue] at (7,-.64) {\(V(8m+3)\)};
\end{tikzpicture}
\caption{Each cell is a block of length \(B\). With \(K=8\), a start in residue 3 uses five blocks of one aligned window and three of the next.}
\label{fig:windows}
\end{figure}

\begin{lemma}[Many windows in a single section]\label{lem:many}
For every cutoff \(L\in\N\) some single choice of \(y\) gives at least \(K+1\) distinct windows \(V(i)\) with \(i\ge L\).
\end{lemma}

\begin{proof}
Suppose a cutoff \(L\) fails. For each \(y\), count the length-\(t\) factors of \(W(L)W(L+1)\cdots\) as a word over the block alphabet, writing the count as \(p_t\). The counts start at \(p_0=1\), are nondecreasing by right extension, and end at \(p_K\le K\). Hence \(p_t=p_{t+1}\) for some \(0\le t<K\). The prefix map from the length-\((t+1)\) factors onto the length-\(t\) factors must be bijective. Every length-\(t\) factor has a unique right extension.

If \(t=0\), the entire tail is constant in blocks. Otherwise successive length-\(t\) factors follow a deterministic transition on at most \(K\) states. After at most \(K\) steps that sequence is periodic with period at most \(K\), and its first symbols give the blocks. This is the elementary one-sided factor argument of Morse and Hedlund \cite{MH}. Although \(t\) and the period can depend on \(y\), the integer
\[
                 B\lcm(1,2,\ldots,K)
\]
is a period of every original section from \((L+K)B\) onward. It is a uniform eventual period, a contradiction.
\end{proof}

Uniformity in Lemma~\ref{lem:many} has a limited but essential scope. The section may change when \(L\) or \(B\) changes. All windows used next for a single scale will come from one section.

\subsection{Representatives with room for both signs}

The cutoff used to select windows must allow the start of a representative to move to the left. A representative chosen at the first occurrence after a cutoff could cross that cutoff after the shift. We enforce stability between two different cutoffs.

\begin{proposition}\label{prop:scale}
Put \(D=Kq^2\). For every \(R\ge1\) and \(B=b^j\), there exist a tuple \(y\) and at most \(D^2\) addresses \(a_\nu\ge R\) with the following property. For any \(x=B\delta\), \(\delta\in\Z\), \(|x|<R\),
\begin{equation}\label{eq:detect}
 h(a_\nu+x,y)=h(a_\nu,y)\quad\text{for all }\nu
      \quad\Longrightarrow\quad b\mid\delta.
\end{equation}
\end{proposition}

\begin{proof}
Take \(L=(D+2)R\) in Lemma~\ref{lem:many} and fix its section. For each \(r\in\Z/K\Z\) and \(t=1,\ldots,D+2\) define
\[
             F_r(t)=\{V(i):i\ge tR,\ i\equiv r\pmod K\}.
\]
The sets decrease with \(t\), and \(\sum_r |F_r(t)|\le D\) by Lemma~\ref{lem:aligned}. Among the \(D+1\) transitions there must be one at which the sum does not decrease. Fix such a \(t\), so
\begin{equation}\label{eq:plateau}
                  F_r(t)=F_r(t+1)\quad\text{for every }r.
\end{equation}
Write \(\mathcal V=\bigcup_r F_r(t)\). The choice of the last cutoff ensures \(|\mathcal V|\ge K+1\).

For each pair \(r,V\) with \(V\in F_r(t)\), choose by \eqref{eq:plateau} a start \(i\ge(t+1)R\) in residue \(r\) giving window \(V\). For every \(V'\ne V\) in \(\mathcal V\) select one position \(0\le v<KB\) where \(V\) and \(V'\) differ. Include address \(iB+v\). The number of representative pairs is at most \(D\), and each has fewer than \(D\) rivals. Every address is at least \(R\).

Now \(|\delta|<R\), since \(B\ge1\). Even for a negative shift the new start \(i+\delta\) is at least \(tR\). Its window is in \(\mathcal V\). Agreement of all tests forces it to equal \(V\), because the address chosen against any different candidate would otherwise fail. It follows that
\[
                         F_r(t)\subseteq F_{r+\delta}(t)
                     \qquad(r\in\Z/K\Z).
\]
Successive inclusions return to their starting point, so all sets along an orbit of addition by \(\delta\) are equal. There are \(\gcd(K,\delta)\) such orbits, with the usual convention \(\gcd(K,0)=K\). Consequently
\[
              K+1\le|\mathcal V|\le q^2\gcd(K,\delta).
\]
By \eqref{eq:composite} the gcd must be divisible by \(b\), proving \eqref{eq:detect}.
\end{proof}

Only one location of disagreement per rival was used. This keeps the number of comparisons bounded even though \(B\) can be exponentially large. The addresses in this proof have so far been unrestricted in length.

\section{Short tests and their construction}\label{sec:short}

\subsection{A relation recognizing a successful list}

For fixed \(b,q,K,D,h\), consider tuples
\[
                   (B,R,y,a_1,\ldots,a_{D^2}).
\]
Require \(R\ge1\), \(B\) a power of \(b\) and every \(a_\nu\ge R\). For all \(z\) such that
\begin{equation}\label{eq:zscale}
                  0<z<R,\qquad B\mid z,\qquad bB\nmid z
\end{equation}
require both
\[
 \bigvee_\nu h(a_\nu+z,y)\ne h(a_\nu,y),
 \qquad
 \bigvee_\nu h(a_\nu-z,y)\ne h(a_\nu,y).
\]
The disjunctions can use different addresses. The subtraction in the second one is expressed by introducing a nonnegative \(w\) and requiring \(w+z=a_\nu\). Such a \(w\) always exists for the indicated parameters. Lemmas~\ref{lem:logic} and \ref{lem:bpower} give a finite automaton recognizing this relation. This automaton is independent of the scale \(j\) and the desired range of shifts.

For any allowed \(B,R\) the tuple of remaining coordinates exists by Proposition~\ref{prop:scale}, using repeats or extra addresses to fill unused positions. If \eqref{eq:zscale} is empty, any section and addresses meeting the size condition will work. Crucially, the relation specifies the end result of the representative construction. It contains no enumeration of the window words.

\begin{lemma}[Short selection]\label{lem:pump}
Let a fixed recognizable relation have two distinguished input coordinates \(B,R\) and a fixed number of output coordinates. If an output tuple exists, one exists with simultaneous length at most \(m+c\), where \(m\) is the simultaneous length of \(B,R\) and \(c\) is a constant depending only on the automaton.
\end{lemma}

\begin{proof}
Determinize the automaton. Take a shortest accepted word over all output choices and all common paddings. Before the significant length-\(m\) suffix both input tracks have zeros. If this prefix has more columns than the number of states, a repeated state permits deletion of a nonempty loop contained in the prefix. The remaining input still represents \(B,R\) and has positive length. Whatever changes occurred in the other coordinates give a valid shorter output, a contradiction.
\end{proof}

\subsection{Using unary length}

For the logarithmic-space statement we use \(R=b^n\). This covers all desired shifts, since \(b^n\ge2^n\). It also makes the input digit tracks trivial to generate. We measure the workspace of a deterministic machine with read-only \(1^n\) and a write-only output tape. The output coordinates can be supplied in base \(b\), padded to a specified length.

\begin{proof}[Proof of Theorem~\ref{thm:shift}]
Loop over \(j=0,\ldots,n-1\), using \(B=b^j\), \(R=b^n\). Let \(c\) be the constant in Lemma~\ref{lem:pump} for the relation just constructed. Use exactly \(N=n+1+c\) columns by allowing leading zero padding. Output a successful tuple for each \(j\) in the following deterministic way.

At each position the \(B,R\) tracks have specified digits computable from the position and \(j,n,N\). To decide which output column to use, try the columns in a fixed order. From the resulting candidate state, scan the remaining positions, storing just the subset of all states reachable by some output suffix up to the position being scanned. Initially this subset contains only the candidate state. At each step use all output columns and the prescribed input digits. A completion exists precisely if the final subset contains an accepting state. Use the first candidate with a completion, retaining its state for the next position. Existence at every step follows inductively from Lemma~\ref{lem:pump} and correctness of the completion test.

All state subsets take constant space since the automaton is fixed. The loop indices and positions require \(O(\log(n+2))\) bits. Recomputing suffix reachability takes polynomial time. The simultaneous output word for each scale contains the common \(y\) and all addresses. If a sequential list of pairs is wanted, repeat selection for each address, copying only the appropriate tracks. The deterministic order reproduces the same tuple. Known reference outputs can be computed by simulating \(h\) on the emitted columns.

An undetected \(x\) of magnitude below \(2^n\) is divisible by \(b^0\). If \(b^j\mid x\), the tests at scale \(j\) imply \(b^{j+1}\mid x\), by the applicable sign in \eqref{eq:zscale} whenever \(x\ne0\). Induction gives \(b^n\mid x\), so \(x=0\). The converse is immediate. There are \(D^2 n\) tests and \(N\) columns per test.
\end{proof}

The length bound permits ordinary polynomial-time conversion of the emitted addresses to binary. The logarithmic-space construction itself only needs digit relations in the stipulated base.

\subsection{A converse for prescribed translations}

The requirement that the addresses stay at least as large as the shift radius reflects that both signs must keep the arguments nonnegative. Under this natural restriction one can characterize precisely when lists exist, independently of computational cost.

\begin{corollary}\label{cor:no}
For a fixed automatic array, the first coordinate has no uniform eventual period if and only if for arbitrarily large \(R\) there are finite lists with \(a_\nu\ge R-1\) satisfying \eqref{eq:tests} for all \(|x|<R\).
\end{corollary}

\begin{proof}
The power radii provided by Theorem~\ref{thm:shift} give the forward implication. Conversely, if \(m\) is a uniform period with threshold \(T\), then for \(R>\max(m,T)\) all addresses meet the threshold. The shift \(m\) passes every test.
\end{proof}

\begin{example}[The section can carry all the information]
For \(h(u,y)=\one[u=y]\) one address \(a=y=R\) suffices. Conversely any fixed finite choice of sections has a common constant tail in \(u\). The freedom to use a section depending on \(n\) is essential in this example. The same phenomenon occurs for \(\one[u\le y]\), where testing the two addresses \(y\) and \(y+1\) around one sufficiently large \(y\) detects the two different signs.
\end{example}

\begin{example}[A sparse unary set]
Let \(h\) indicate powers of \(b\). This is automatic and no positive period works on its tail because the gaps grow. Choose a power \(b^k\ge2R\). Both neighboring powers are at distance at least \(R\), so the single address \(b^k\) detects every required shift. Thus the linear upper bound is a common bound for automatic arrays and need not be sharp for a given one.
\end{example}

\begin{example}[Composite bases]
In base 6 a shift at scale \(6^j\) may have quotient \(2^s\) or \(3^s\) for a large \(s\), hence need not act transitively on residues modulo \(K=6^\ell\). In the first case at most \(2^\ell\) orbits occur and in the second at most \(3^\ell\) occur. If \(2^\ell\ge q^2\), then \(3^\ell q^2\le K\), excluding both cases. This illustrates why the orbit count in Proposition~\ref{prop:scale} uses the gcd with \(K\).
\end{example}

\section{From translations to counting}\label{sec:absent}

\subsection{The evaluation problem}

For \(h:\N^d\to\N\), denote by \(\eval_h\) the problem of returning
\[
         h\big(\# C_1,\ldots,\# C_d\big)
\]
on \(d\) Boolean circuits with explicit input lists, where \(\# C\) is the number of accepting input assignments. Extend by zero on syntactically malformed instances. We regard outputs as integers in binary. The same circuit may occur several times and the input widths may differ.

\begin{lemma}\label{lem:universal}
The assertion \(\cl h\) is equivalent to \(\eval_h\in\sh\).
\end{lemma}

\begin{proof}
Circuit acceptance counts belong to \(\sh\) by guessing the inputs and evaluating. Apply closure on valid encodings, with a preliminary validity check. Conversely, given the witness predicates for \(F_i\), construct, with \(x\) fixed, a circuit with the witness bits as inputs computing each predicate. The usual polynomial-time tableau construction can be made deterministic gate by gate. One can encode the configurations up to the time bound and use the fixed local transition rule to produce each next configuration, with a halted configuration copied forward. Only the original witness bits are free. This gives a polynomial-time substitution into \(\eval_h\).
\end{proof}

\begin{proposition}[Equality by parallel evaluations]\label{prop:eq}
If an automatic \(h\) fails uniform eventual periodicity in one coordinate, equality of any two counts with witnesses of width below \(n\) reduces to \(O(n)\) nonadaptive calls to \(\eval_h\), for a polynomially bounded width parameter \(n\) computable in polynomial time. All comparisons after these calls are equalities to constants computable before the calls.
\end{proposition}

\begin{proof}
After permuting the coordinates suppose the first fails. On an input \(x\) obtain the list from Theorem~\ref{thm:shift}. Let the two counts be \(F(x),G(x)<R=2^n\). For each pair \((a_\nu,y_\nu)\) use the tuple
\begin{equation}\label{eq:translate}
             \big((a_\nu-R)+F(x)+(R-G(x)),\ y_\nu\big).
\end{equation}
It consists of counts by Lemma~\ref{lem:arithmetic}, uniformly in \(x,\nu\), since \(a_\nu\ge R\) and the coordinates have polynomially many bits. The circuit substitutions from Lemma~\ref{lem:universal} give the desired queries. Test each answer against \(h(a_\nu,y_\nu)\). Agreement of all answers is equivalent to equality of \(F,G\) by \eqref{eq:tests}.
\end{proof}

It is important that the lists be computable before any call, and that a \emph{single} tuple of counting functions on an input carrying the index \(\nu\) suffice. An assumption of closure for each fixed index in isolation would provide no uniform family of verifiers as the number of indices grows. On an invalid index the input tuple can be set to the zero vector. All small-output bounds still hold on that extension.

\begin{corollary}
For an automatic \(S\subseteq\N\) that is not ultimately periodic, the language of circuits with \(\# C\in S\) is \(\ce\)-hard under polynomial-time truth-table reductions.
\end{corollary}

\begin{proof}
Use \(h=\one_S\). In Proposition~\ref{prop:eq}, each evaluation is now a bit. The final Boolean rule is a conjunction of literals with the signs specified in advance.
\end{proof}

\subsection{The first row}

\begin{proposition}\label{prop:first}
If \(h\) satisfies the hypotheses of Proposition~\ref{prop:eq}, then \(\cl h\) is equivalent to \(\pp=\up\).
\end{proposition}

\begin{proof}
Suppose \(\cl h\) holds. By Lemma~\ref{lem:dickson} there must be some decrease, so Lemma~\ref{lem:decrease} gives \(\up=\cu\). The value of each query of Proposition~\ref{prop:eq} is a count bounded by \(\max h\), a fixed constant. The same bound covers malformed encodings returned as zero. By Lemma~\ref{lem:small} the uniform evaluation problem has a unique certificate for its value. By Lemma~\ref{lem:transcript} the equality decision has a unique certificate for its value, in particular an unambiguous positive test. Lemma~\ref{lem:equal} gives \(\pp=\up\).

Conversely a fixed automaton on base-\(b\) digits can be evaluated in polynomial time on a tuple in binary. Successive division with remainder converts the digits and the total number of columns is linear in the maximum input length. Lemma~\ref{lem:equal} supplies closure.
\end{proof}

\begin{example}[The Thue--Morse bit]\label{ex:tm}
Let \(h(u)\) be the parity of the binary digit sum. The two-state automaton toggles on reading one. To see that no eventual period \(m>0\) exists, compare \(2^k-m\) with \(2^k\) at all sufficiently large \(k\). The \(k\) low digits of \(2^k-m\) are the complement of those of \(m-1\), filled out to length \(k\). Its digit sum is \(k-s_2(m-1)\), where \(s_2\) denotes binary digit sum. Its parity alternates while \(h(2^k)=1\). Thus closure under digit-sum parity gives the first row. In comparison, the least significant bit of \(u\) has period two and will require just \(\px=\up\).
\end{example}

\begin{example}[Polynomially many tests as one verification]
Suppose the output is \(5+3h(u)\) for the map of Example~\ref{ex:tm}. A counting machine for this expression has either five or eight successes. For one queried input, a sorted list of eight proves the larger value. A sorted list of five alone might be a sublist of eight. A decrease of this operation gives complement closure in \(\up\), so the failure of the eight-list test also has a unique certificate. This makes the simultaneous comparison in Proposition~\ref{prop:eq} possible regardless of the sequence of reference bits.
\end{example}

\section{Prime divisors of uniform periods}\label{sec:primes}

In this section every coordinate has a uniform eventual period. No assumption on how \(h\) is given is needed. Equation \eqref{eq:reps} provides a finite description.

\subsection{Isolating a prime-length word}

\begin{lemma}\label{lem:prime}
For every prime \(p\mid M\) there exist \(i,z,s\), with \(z\in\N^d\) and \(s\ge1\), such that the word
\[
                        H(t)=h(z+st e_i),\qquad t\ge0,
\]
has least period \(p\) from zero.
\end{lemma}

\begin{proof}
Choose \(i\) with \(p\mid m_i\) and let \(s=m_i/p\). If \(h(z)=h(z+s e_i)\) whenever \(z_i\ge T_i\), then \(s\) is a smaller uniform eventual period. Hence there is a \(z\) in that range for which the values differ. The word has period \(p\) and is nonconstant. Any invariance under a nonzero shift modulo \(p\) would make it constant, since that shift generates the cyclic group.
\end{proof}

Here \(z_i\) must be large, but the other coordinates can be small. The construction therefore detects the prime divisors in Example~\ref{ex:face}.

\begin{proposition}\label{prop:rotation}
If \(\cl h\) holds, the residue of any \(F\in\sh\) modulo each prime \(p\mid M\) has a unique certificate for its value. In particular \(\mathcal R(M)\) holds.
\end{proposition}

\begin{proof}
Take \(H\) from Lemma~\ref{lem:prime}. For \(0\le a<p\) the expressions \(H(F+a)\) are counts by closure, since the inputs \(z+s(F+a)e_i\) are tuples of counts. Form their tagged disjoint sum. Its total number of successes is the constant
\[
                         S=\sum_{a=0}^{p-1}H(a).
\]
Guess all \(S\) tagged successful witnesses in strictly increasing order. The complete list is unique. Counting witnesses of each tag in that list gives the ordered tuple
\[
                    \big(H(F),H(F+1),\ldots,H(F+p-1)\big).
\]
It is a cyclic shift of the tabulated \(p\)-tuple. Its shift is unique by the least-period condition and yields \(F\bmod p\). Requiring this residue to be nonzero puts \(\modp\) in \(\up\). The reverse inclusion holds because a Boolean count is its own residue.
\end{proof}

The method never requires the occurrence of a unique maximum symbol in the word. For example, a word of length five with values \(2,4,2,4,4\) has three occurrences of its maximum. All five rotations are nevertheless distinct. The certificate is one complete list of length sixteen whose five frequencies distinguish the rotations.

\subsection{From primes to powers}

\begin{lemma}\label{lem:modtest}
For prime \(p\), any residue test \(F\equiv r\pmod p\) for \(F\in\sh\) and \(0\le r<p\) belongs to \(\modp\). If \(\modp=\up\), all such residues have unique certificates for their values, and \(\up=\cu\).
\end{lemma}

\begin{proof}
Use the count
\[
                         1+(p-1)(F+p-r)^{p-1}.
\]
Modulo \(p\) it is 1 in the specified residue and 0 elsewhere by Fermat's theorem. All factors are nonnegative and \(p\) is fixed. This also gives closure of \(\modp\) under complement by taking \(r=0\). Under the assumed equality, guess a residue and verify it by its unambiguous test. Exactly one residue is correct.
\end{proof}

\begin{lemma}[Digits of a count]\label{lem:digits}
For a prime \(p\), the \(j\)-th digit from the right of \(F\) in base \(p\), starting at \(j=0\), satisfies
\begin{equation}\label{eq:lucas}
                     f_j\equiv\binom{F}{p^j}\pmod p .
\end{equation}
If \(F\in\sh\) and \(p^j\) is polynomially bounded and polynomial-time computable, the integer on the right before reduction is a count.
\end{lemma}

\begin{proof}
For \(F=\sum_i f_i p^i\), expand in \(\F_p[X]\) to get
\[
                 (1+X)^F=\prod_i(1+X^{p^i})^{f_i}.
\]
The factors at \(i<j\) have total degree at most \(p^j-1\), and factors above \(j\) contribute only their constant terms at degree \(p^j\). The desired coefficient is \(f_j\). This is the single-digit case of Lucas's binomial congruence \cite{Lucas}. Apply Lemma~\ref{lem:arithmetic} for the counting assertion.
\end{proof}

\begin{proposition}\label{prop:periodic}
Under \(\mathcal R(M)\) the residues \(F_i\bmod m_i\) of any tuple of counts have unique certificates for their joint value. Consequently \(\pi(F_1,\ldots,F_d)\) belongs to \(\sh\).
\end{proposition}

\begin{proof}
For each \(p^a\) exactly dividing \(m_i\), use Lemmas~\ref{lem:digits} and \ref{lem:modtest} at \(j=0,\ldots,a-1\). This certifies all digits needed for \(F_i\bmod p^a\). The moduli are constants, and the residues uniquely determine \(F_i\bmod m_i\) by the Chinese remainder theorem. The case \(m_i=1\) is deterministic. The joint residue determines \(\pi\) by Definition~\ref{def:period}. Finish by Lemma~\ref{lem:transcript}.
\end{proof}

This proves the row \(M>1\), \(h=\pi\) in Theorem~\ref{thm:main}. A salient feature is that prime powers affect the number of digit tests but do not change the class equalities required.

\section{Exceptional values and thresholds}\label{sec:exceptions}

\subsection{One progression with a distinguished first value}

\begin{lemma}\label{lem:exception}
If \(h\ne\pi\), there exist \(z\in\N^d\), an index \(i\) and a positive multiple \(k\) of \(m_i\) such that for some \(A\ne B\)
\[
              h(z+kt e_i)=
                    \begin{cases}
                     A,&t=0,\\
                     B,&t\ge1 .
                    \end{cases}
\]
\end{lemma}

\begin{proof}
Choose a tuple where \(h\) differs from its continuation. In order \(1,\ldots,d\), add a sufficiently large positive multiple of \(m_i\) in the \(i\)-th coordinate to put it above its threshold. The value at the end differs from the value at the beginning. Take any step where it changes, denote its starting point by \(z\), and let \(k\) be the added multiple. After that step any further additions of \(k\) in the same coordinate leave the value unchanged.
\end{proof}

\begin{proposition}\label{prop:exnecessary}
Suppose \(h\ne\pi\). If \(\cl h\) holds then \(\np=\up\). If in addition there is any decrease, then \(\np=\cn=\up\).
\end{proposition}

\begin{proof}
For arbitrary \(F\in\sh\), the tuple \(z+kF e_i\) in Lemma~\ref{lem:exception} consists of counts. The value of \(h\) on this tuple is a count assuming just the constants \(A,B\), with the first corresponding to zero. Certify the larger value by Lemma~\ref{lem:largest}. As \(F\) varies, if \(B>A\) this gives \(\np\subseteq\up\), and if \(A>B\) it gives \(\cn\subseteq\up\). In the latter case \(\cn\subseteq\up\subseteq\np\) implies equality of all three by taking complements. In the former case a decrease anywhere supplies \(\up=\cu\) by Lemma~\ref{lem:decrease}. This also suffices.
\end{proof}

\begin{proposition}\label{prop:exsufficient}
Suppose \(\mathcal R(M)\) and \(\np=\cn=\up\). Then \(\cl h\) holds for every map with the indicated uniform periods.
\end{proposition}

\begin{proof}
For each \(i\) and \(1\le t\le T_i\), the predicate \(F_i\ge t\) belongs to \(\np\), by guessing \(t\) distinct witnesses. Under the assumption the answer has unique certificates on both sides. These comparisons determine whether \(F_i<T_i\) and its exact value in that event. For \(F_i\ge T_i\) use Proposition~\ref{prop:periodic} to find its residue modulo \(m_i\). These two pieces determine each \(r_i(F_i)\) in \eqref{eq:reps}. Lemma~\ref{lem:transcript} now yields the desired count.
\end{proof}

For \(M>1\), the condition \(\mathcal R(M)\) supplies complement closure of \(\up\) by choosing any prime divisor and using Lemma~\ref{lem:modtest}. Thus \(\np=\up\) in the third row suffices together with \(\mathcal R(M)\).

\subsection{Monotone maps}

The remaining nonconstant case with no decrease deserves a separate proof. The hypothesis \(\np=\up\) lets us verify each positive threshold. Reconstructing the small input counts exactly would ask also for negative information.

\begin{proposition}\label{prop:mon}
Let \(h:\N^d\to\N\) be nonconstant, finite-valued and coordinatewise nondecreasing. Then \(\cl h\) holds exactly when \(\np=\up\).
\end{proposition}

\begin{proof}
Lemma~\ref{lem:dickson} gives \(M=1\), so the continuation is constant and Lemma~\ref{lem:exception} applies. Necessity follows from Proposition~\ref{prop:exnecessary}.

For sufficiency fix a tuple of counts. For each \(1\le t\le\max h\), the upper level set is a finite union of upper orthants. Testing whether the tuple belongs to one specified orthant is a conjunction of comparisons to fixed lower bounds and lies in \(\np\). The union is also in \(\np\). Use \(\np=\up\) for this whole union test, so the possible choice of several witnessing orthants creates no multiplicity. Tag the level \(t\) and use its unambiguous machine. The total number of successes across the tags is
\[
       \sum_{t=1}^{\max h}\one[h(F_1,\ldots,F_d)\ge t]
                    = h(F_1,\ldots,F_d).
\]
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Proposition~\ref{prop:effective} gives the decision of the row and Proposition~\ref{prop:first} handles the first one. When \(M>1\), Proposition~\ref{prop:rotation} gives all modular conditions. They suffice for \(h=\pi\) by Proposition~\ref{prop:periodic}. For \(h\ne\pi\), Propositions~\ref{prop:exnecessary} and \ref{prop:exsufficient}, with complement closure as just observed, give the additional condition. When \(M=1\) the continuation is constant, so every nonconstant map has an exception. The case with a decrease follows from the same two propositions, and the other nonconstant case is Proposition~\ref{prop:mon}. A constant is a count without any assumption.
\end{proof}

\begin{example}[The effect of changing only one value]
The rule \(h(u)=\one[u\ge2]\) requires \(\np=\up\). Changing \(h(0)\) to one leaves a decrease from zero to one in the argument and gives the criterion \(\np=\cn=\up\). For another example, take a rule of period four whose values on \(0,1,2,3\) are \(7,8,8,7\). Its criterion is \(\px=\up\). Change its value just at \(u=1\) to nine. The new function still has least eventual period four, and now \(\np=\up\) is required in addition. All these examples follow from the table without any assumption that the resulting criteria are inequivalent.
\end{example}

\section{Rational linear representations}\label{sec:matrix}

We turn to maps whose output need not be bounded. Finite-valued test methods alone can miss the magnitude of a slowly growing output. Our replacement for the aligned-window argument is a search for a word ordered first by length and then lexicographically among the words crossing a prescribed threshold.

\subsection{Representations and signatures}

For the alphabet \(\Sigma=\Sigma_b^d\), let \(\lambda\) be a rational row, \(\gamma\) a rational column and \(A_c\) a square rational matrix for each \(c\in\Sigma\), all of dimension \(r\). A word \(w=c_1\cdots c_m\) has matrix \(A_w=A_{c_1}\cdots A_{c_m}\), with the identity for the empty word. Assume
\[
                        h(z)=\lambda A_w\gamma\in\N
\]
when \(w\) is the canonical representation of \(z\). In this section we write \(h(w)\) for the value on a word after the following normalization. Make the value zero on every noncanonical word, including the empty word. Indeed the language of canonical words is regular. Tensor each matrix with the transition matrix of its indicator automaton, and use the corresponding tensor products of initial and final vectors. This multiplies the series by the indicator of canonical words. Use the same notation for the resulting representation, increasing \(r\) if needed.

A fixed rational representation can be evaluated exactly in polynomial time. Clear a positive common denominator \(D\) of all entries, including the row and column. After \(m\) letters the denominator \(D^{m+2}\) suffices, and the absolute numerator is at most \(r^{m+1}H^{m+2}\), where \(H\ge1\) bounds the scaled entries. Intermediate vectors have similar bounds. The bit lengths are \(O(m+1)\) with constants depending on the representation.

\begin{lemma}[Suffix signatures]\label{lem:sig}
There are words \(u_1,\ldots,u_s\), with \(s\le r\), for which the vector
\begin{equation}\label{eq:sig}
                         v(w)=(h(wu_i))_{i=1}^s
\end{equation}
determines \(h(w)\) and \(v(wc)\) for every \(c\in\Sigma\) by fixed rational linear maps. If \(v(w)=v(w')\), then \(h(wu)=h(w'u)\) for every word \(u\).
\end{lemma}

\begin{proof}
Take columns \(A_{u_i}\gamma\) forming a basis of the span of all \(A_u\gamma\). Such a basis can be constructed beginning with \(\gamma\) if nonzero, adjoining independent columns obtained by left multiplication by the \(A_c\), and stopping once the span is invariant. The column \(\gamma\) and every \(A_c A_{u_i}\gamma\) are fixed linear combinations of this basis. Multiplying by \(\lambda A_w\) yields the required maps. The same holds with \(A_u\gamma\) for any \(u\).
\end{proof}

If \(s=0\), the series is identically zero. Henceforth suppose \(s\ge1\) and let \(L=\max_i|u_i|\). The coordinates in \eqref{eq:sig} are nonnegative integers even when some entries of the linear maps have signs or denominators. This is where integrality of the series is useful.

\begin{proposition}[Bounded range]\label{prop:bound}
If \(h\) is bounded on canonical words, it is \(b\)-automatic.
\end{proposition}

\begin{proof}
The normalized series is bounded on all words, so only finitely many integer signatures occur. Use these signatures as states, with the transitions and output of Lemma~\ref{lem:sig}. This computes the canonical values. Add a waiting state for common leading zeros as in Section~\ref{sec:automatic}. The outputs on noncanonical words of the normalized series were only used in constructing the states.
\end{proof}

\subsection{The first word crossing a level}

Order the digit columns lexicographically by the ordinary digit order. Order words first by length, shortest first, and then lexicographically by columns. The lemma below does not require a growth bound on the series.

\begin{lemma}[First crossing]\label{lem:firstword}
For a positive integer \(T\), suppose some word has value at least \(T\). Let \(w_*\) be the first such word. Then
\[
              |w_*|\le T^s+L,\qquad T\le h(w_*)\le C_0 T
\]
for a constant \(C_0\) depending only on the representation. Given \(1^T\), the word can be found in deterministic time polynomial in \(T\). If no such word exists the same procedure reports this.
\end{lemma}

\begin{proof}
Let \(m=|w_*|\). For any prefix \(w\) of length strictly below \(m-L\), all the words \(wu_i\) are shorter than \(w_*\). Their values are therefore in \([0,T)\). These early prefixes have distinct signatures. A repetition would allow the segment between the two prefixes to be deleted, keeping the final value by Lemma~\ref{lem:sig}. The shorter word would still be canonical because its output is positive. There are at most \(T^s\) possible signatures at those prefixes, proving the length bound.

Take \(A\ge1\) bounding the operator norms in the maximum norm of every one-letter signature transition and of the output functional. If \(m>L\), the prefix of length \(m-L-1\) has signature norm less than \(T\). The remaining \(L+1\) transitions and final output give an upper bound \(A^{L+2}T\). When \(m\le L\) the initial norm is fixed. Enlarging \(C_0\) gives the claimed bound in both cases.

For the search, keep at each length the lexicographically least word reaching each distinct signature. Extend these words by every column and retain the least word for each new signature. The lexicographically first representative property follows by induction. Any discarded prefix can be replaced by an earlier prefix of the same length with the same future outputs and signatures. At each length test all retained signatures for output at least \(T\). Stop at the first successful length, or after \(T^s+L\) if no word qualifies.

To see that this takes polynomial time, suppose there is a first successful length \(m\). At every length \(t<m-L\), \emph{all} signatures have coordinates below \(T\), because appending any basis suffix produces a word of length less than \(m\). At the remaining lengths up to \(m\), the fixed norm bound applied at most \(L+1\) times shows that every signature has norm at most \(C_1 T\) for a fixed \(C_1\). If there is no successful word all signatures everywhere have coordinates below \(T\). Thus there are at most \((1+\floor{C_1 T})^s\) signatures per layer after increasing \(C_1\) to at least one. The dimension, the number of columns and all transition denominators are fixed. Integer signatures of this size can be updated exactly, and even storing each word in full uses polynomial space and time. This proves the search assertion.
\end{proof}

This proof bounds the amount by which a first output can overshoot its threshold. It uses the normalization on noncanonical words twice, once in the pigeonhole argument and once in bounding the search for the first successful layer.

\begin{corollary}[A bound from below on maxima]
If the representation is unbounded, then for every \(m>L\) some canonical word of length at most \(m\) has value at least \(\floor{(m-L)^{1/s}}\).
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:firstword} to this positive integer threshold, using unboundedness.
\end{proof}

\subsection{Two comparisons at one address}

The next observation explains the relevance of the order on words. Fix a tuple \(z\). Decreasing any one positive coordinate, holding all the others fixed, decreases the canonical word in the stipulated order. The length cannot increase. If it stays the same, the first altered digit of that coordinate decreases and the other coordinates have unchanged digits. This gives the lexicographic decrease of the column word.

\begin{proposition}\label{prop:two}
Suppose \(h\) is unbounded and \(h(z)\le C(1+\len(z))^a\) with positive integer constants \(C,a\). Given \(1^n\), let \(R=2^n\). In polynomial time one can construct a tuple \(z\) of polynomial bit length, a coordinate \(i\) with \(z_i\ge R\), and a known integer \(H=h(z)\) of polynomial \emph{value} such that
\begin{equation}\label{eq:two}
                h(z-te_i)<H\qquad(1\le t\le R).
\end{equation}
\end{proposition}

\begin{proof}
Every tuple in \([0,R)^d\) has at most \(n\) digits for \(n\ge1\), since \(b\ge2\). Choose \(T=C(n+2)^a+1\) and find the first word of value at least \(T\) by Lemma~\ref{lem:firstword}. It represents a tuple \(z\) outside this box. Choose the least coordinate index with \(z_i\ge R\). All the words corresponding to \(z-te_i\) as in \eqref{eq:two} occur earlier, so their values are \(<T\le H\). The lemma gives \(H\le C_0 T\) and the required bounds on length and construction time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mat}]
The bounded assertion is Proposition~\ref{prop:bound}. For the unbounded case take \(F,G\in\sh\) of width below \(n\), and use Proposition~\ref{prop:two}. Form the two tuples
\[
                  z+(F-G)e_i,\qquad z+(G-F)e_i .
\]
Both are tuples of counts, by the arithmetic used in \eqref{eq:translate}. When \(F=G\), both evaluations give \(H\). Otherwise one of the arguments equals \(z-te_i\) for \(1\le t<R\), making the corresponding value strictly less than \(H\). This proves the two-query reduction.

Assume closure and use a counting machine for each evaluation. Guess a sorted list of \(H\) successful witnesses for each. At equality both lists must be complete, giving one joint certificate. Off equality one list cannot exist. The other count might exceed \(H\), which is harmless because verification requires both lists. Since \(H\) has polynomial value the lists have polynomial length. This puts equality in \(\up\). Apply Lemma~\ref{lem:equal} for both directions, using polynomial-time evaluation of the matrices in the converse.
\end{proof}

The construction needs a growth hypothesis to ensure that the first crossing of a polynomially sized threshold already occurs outside a box of exponential side. For the identity function on nonnegative integers, the crossing of \(T\) occurs at \(T\) itself. The first-crossing lemma remains valid in that example, yet the coordinate cannot serve as a center for both signs of exponentially large differences.

\subsection{Examples and operations on representations}

\begin{example}[Digit sums]
On reading digit \(c\) replace a row \((u,1)\) by \((u+c,1)\). Starting with \(u=0\) and reading all digits yields their sum. The maximum is linear in the length, and the values on words of repeated ones are unbounded. Thus closure under \(s_b(F)\) for arbitrary counts \(F\) is equivalent to \(\pp=\up\). In base two, a direct address for \eqref{eq:two} is \(2^n-1\) if the desired differences are at most \(2^n-1\). Taking \(2^{n+1}-1\) covers the full radius \(2^n\).
\end{example}

\begin{example}[Counts of a pattern]
Fix a nonempty digit word \(v\) of length \(r\). Remember the last at most \(r-1\) digits in a deterministic automaton, starting with the empty suffix. Each transition indicates by a bit whether the new suffix of length \(r\) is \(v\). Adjoin an accumulator to the unit row vector of states. On input \(c\), multiply that state vector by the transition matrix, and add the dot product of the old state vector with the column of increment bits to the accumulator. This is a linear update on the augmented row. It counts overlapping occurrences. The canonical words formed by a leading one and arbitrarily many copies of \(v\) have unbounded outputs, and the output is at most the length.
\end{example}

\begin{example}[Combinations]
Direct sums of representations give sums of series. Tensor products give pointwise products, by multiplying the rows, transitions and columns in the tensor product. Thus any polynomial in finitely many such digit statistics with rational coefficients, nonnegative integer values on canonical words and unbounded range has the same criterion provided each statistic has polynomial growth in the digit length. For instance \((s_2(u)-s_2(v))^2\) has this property. The squared difference can be very small when both digit sums are large. The first-crossing argument places no monotonicity condition on their combination.
\end{example}

\section{Deterministic and signed outputs}\label{sec:targets}

The proof gives criteria for two other output models. They illustrate why monotonicity enters the classification for \(\sh\). A signed count can subtract a membership indicator from one, and a deterministic computation can flip a Boolean answer. Both operations remove the asymmetry between positive and negative tests.

For function classes \(\mathcal A,\mathcal B\), with \(\mathcal A\) consisting of nonnegative integer functions, write \(\tcp{\mathcal A}{\mathcal B}{h}\) if \(h(F_1,\ldots,F_d)\in\mathcal B\) for all \(F_i\in\mathcal A\). Write \(\fp\) for polynomial-time computation with integer output in binary. Use the pairs
\[
        (\mathcal B,\mathcal D)=(\fp,\pc)\quad\text{or}\quad
                        (\gp,\spp).
\]
Thus a Boolean function belongs to \(\mathcal B\) exactly when its language belongs to \(\mathcal D\). Define
\[
       \mathcal R_{\mathcal D}(M)\quad\Longleftrightarrow\quad
                \modp=\mathcal D\quad\text{for each prime }p\mid M .
\]

\begin{theorem}\label{thm:target}
For either pair above and any automatic \(h\) the following are exact criteria for \(\tcp{\sh}{\mathcal B}{h}\).
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{.45\linewidth}p{.48\linewidth}@{}}
\toprule
Form & Criterion\\
\midrule
A uniform period is missing & \(\pp=\mathcal D\)\\
All periods exist, \(h=\pi\) & \(\mathcal R_{\mathcal D}(M)\)\\
All periods exist, \(h\ne\pi\) & \(\mathcal R_{\mathcal D}(M)\) and \(\np\subseteq\mathcal D\)\\
\bottomrule
\end{tabular}
\end{center}
For an unbounded map under the assumptions of Theorem~\ref{thm:mat}, the criterion is \(\pp=\mathcal D\).
\end{theorem}

The case \(h\) constant in the second row has \(M=1\), so has an empty list of requirements. The containment \(\np\subseteq\spp\) in the third row need not be strengthened to equality for the arguments below.

\subsection{Interpolation for small integer outputs}

We recall the closure properties needed for \(\gp\), including the uniformity of the binomial operation \cite{FFK,IP}. A signed witness description uses an ordinary polynomial-width string and weight \(-1,0,1\) computed in polynomial time. The sum of these weights is a gap, by counting separately at weights \(+1,-1\), and every gap has such a description by tagging its two counts.

\begin{lemma}\label{lem:gaps}
The class \(\gp\) is closed under polynomial-time substitution, sums over all strings of polynomial length, and uniform products of polynomially many factors. It contains \(\fp\). If \(g\in\gp\) and \(j(x)\) is nonnegative, polynomially bounded and polynomial-time computable, then \(\binom{g(x)}{j(x)}\) belongs to \(\gp\), with the generalized integer binomial convention.
\end{lemma}

\begin{proof}
Substitution and sums use the witnesses and tags of Lemma~\ref{lem:arithmetic}, preserving their signs. For a product use the tuple of witnesses and the product of their weights. This sums to the required product by distributivity. Deterministic integers are differences of their positive and negative parts.

For \(g=F-G\) with \(F,G\in\sh\), take the degree-\(j\) coefficient of \((1+X)^F(1+X)^{-G}\). In the ring of formal power series over \(\Z\) this gives
\begin{equation}\label{eq:genbin}
             \binom{F-G}{j}
               =\sum_{a=0}^j (-1)^a
                    \binom{F}{j-a}\binom{G+a-1}{a}.
\end{equation}
At \(a=0\) the last coefficient is one even when \(G=0\). For \(a>0\) the upper entry is nonnegative. For completeness, \((1+X)^{-G}\) is the \(G\)-th power of \(\sum_{i\ge0}(-X)^i\). Its coefficient at \(a\) counts weak compositions of \(a\) into \(G\) parts with sign \((-1)^a\), giving the displayed formula with the stated conventions. Each unsigned summand is a count by Lemma~\ref{lem:arithmetic}, and there are polynomially many choices of \(a\).
\end{proof}

\begin{lemma}\label{lem:interpolate}
Suppose \(g\in\gp\) and \(0\le g(x)\le K(x)\), where \(K\) is polynomial-time computable and polynomially bounded. Then the exact-value test \((x,j)\mapsto\one[g(x)=j]\) belongs to \(\gp\).
\end{lemma}

\begin{proof}
Reject out-of-range \(j\) deterministically. In the remaining range the identity
\begin{equation}\label{eq:interp}
             \one[g=j]=\binom gj\binom{K-g}{K-j}
\end{equation}
holds because the first factor vanishes below \(j\), the second vanishes above \(j\), and both are one at equality. Apply Lemma~\ref{lem:gaps}. All lower entries in the binomial operations can be set to zero on out-of-range inputs so that the polynomial bound is global.
\end{proof}

The upper bound in \eqref{eq:interp} is a bound in value. Using an exponentially large \(K\) would give no polynomial verification of the two binomial coefficients by this proof.

\begin{lemma}[Composition of exact tests]\label{lem:logicD}
Both choices of \(\mathcal D\) are closed under complements and uniform polynomially many conjunctions. They contain \(\pc\) and are contained in \(\pp\) and in \(\modp\) for every prime \(p\). Suppose a polynomial-time procedure can compute an integer given a polynomial number of answers to adaptive questions drawn from a fixed finite list of languages in \(\mathcal D\). Its output belongs to \(\mathcal B\).
\end{lemma}

\begin{proof}
For \(\pc\) the assertions follow from direct simulation, using Boolean counts. For \(\spp\), complement and conjunction use \(1-g\) and products of indicators. A signed indicator \(U-V\) is positive exactly on the language, and the count \(U+(p-1)V\) equals it modulo \(p\). This gives both inclusions.

Fix a polynomial bound on the number of questions. Given a guessed bit string of that length, run the procedure along those answers. Compute the integer output and multiply it by the indicator for each proposed answer, using its complement when the proposed answer is negative. Require zero padding for bits after the last question. All these factors are uniformly available in \(\gp\) by deterministic substitution, even on false transcripts. The product is a gap. Sum over all bit strings by Lemma~\ref{lem:gaps}. Exactly the true transcript has all indicators equal to one, so the result is the desired integer.
\end{proof}

\subsection{Equality as an intermediate problem}

\begin{lemma}\label{lem:Deq}
For either pair \((\mathcal B,\mathcal D)\), the inclusion \(\ce\subseteq\mathcal D\) is equivalent to \(\pp=\mathcal D\). Under this equality every polynomial-time map of arbitrary nonnegative gaps, with polynomial binary output length in the lengths of its arguments, belongs to \(\mathcal B\).
\end{lemma}

\begin{proof}
The direction from \(\pp=\mathcal D\) follows from the equality test by \(1-(F-G)^2\). In the case \(\mathcal D=\pc\), the hypothesis \(\ce\subseteq\pc\) already implies \(\np=\pc\), by testing zero and taking the complement. The language asking whether a count is at least a given threshold can now guess its exact value and check it in deterministic polynomial time by the hypothesis. This places the threshold question in \(\np=\pc\), and binary search recovers the count. Hence \(\pp=\pc\) and all gaps are polynomial-time computable. This argument avoids a search through exponentially many equality questions.

In the signed case, write \(F,G\in\sh\) and choose a polynomial width long enough for both numerical values. For each candidate pair \((u,v)\), the indicator of \(F=u,\ G=v\) is a gap by the hypothesis and Lemma~\ref{lem:logicD}. Sum this indicator times \(\one[u>v]\) over all such pairs. The sum is in \(\gp\) and is the characteristic function of \(F>G\), proving \(\pp\subseteq\spp\). The reverse inclusion is in Lemma~\ref{lem:logicD}. For arbitrary nonnegative gaps \(g_i=F_i-G_i\), equality \(g_i=u_i\) is equality of \(F_i\) and \(G_i+u_i\). Use the joint indicator of these equalities and sum its product with the deterministic integer \(h(u_1,\ldots,u_d)\). Exactly one canonical tuple contributes. Polynomial binary widths for the candidates suffice because the given gaps have polynomial witness widths.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:target}]
First suppose a coordinate has no uniform period. Under the composition assumption, each query of Proposition~\ref{prop:eq} is a function in \(\mathcal B\), using its uniform index as in that proposition. Exact comparisons with the reference value are in \(\mathcal D\) by deterministic evaluation or Lemma~\ref{lem:interpolate}. The conjunction is in \(\mathcal D\). Hence \(\ce\subseteq\mathcal D\), giving the first criterion. The same proof works with the two evaluations of Proposition~\ref{prop:two} in the unbounded case. There the queried tuples still have polynomial bit length, so polynomial growth provides a uniform polynomial bound on the values of \emph{both} answers. In both cases sufficiency follows from Lemma~\ref{lem:Deq}.

Now suppose all periods exist. For \(p\mid M\), form the rotations from Proposition~\ref{prop:rotation}. Each entry has constant bound, so it can be read by its exact tests in \(\mathcal D\). Comparing a rotation to the finite list of possibilities yields the residue, hence \(\modp\subseteq\mathcal D\), by Lemma~\ref{lem:logicD}. This proves the modular necessity. In the exceptional case Lemma~\ref{lem:exception} and an exact test for the value at positive \(t\) give \(\np\subseteq\mathcal D\).

Conversely the digit tests for \(F_i\bmod m_i\) are in \(\mathcal D\) by Lemmas~\ref{lem:modtest} and \ref{lem:digits} and the modular hypotheses. The proof of the residue test in Lemma~\ref{lem:modtest} uses only the definition of \(\modp\). If \(h=\pi\), the resulting residues suffice. Otherwise the additional hypothesis permits all the fixed lower-bound tests in \eqref{eq:reps}. Evaluation on the resulting finite box is a deterministic operation on the answers, so the conclusion follows from Lemma~\ref{lem:logicD}.
\end{proof}

\section{What changes when the arguments are gaps}\label{sec:gapinput}

We now require \(h\) to operate on all tuples of functions in \(\gn\). Each function is a difference of counts whose \emph{value} is nonnegative on every input. No algorithm recognizing valid descriptions of such differences is needed. The following shorthand covers the three targets.
\[
\begin{array}{c|ccc}
\mathcal B&\fp&\sh&\gp\\
\hline
\mathcal D&\pc&\up&\spp
\end{array}
\]
For the middle column use \(\mathcal R_{\up}(M)=\mathcal R(M)\). Denote the complements of languages in \(\ce\) by \(\operatorname{co}\ce\). Equivalently these are the tests \(g\ne0\) for \(g\in\gp\).

\begin{theorem}\label{thm:gapinput}
For \(\mathcal B\) in the display and \(h\) automatic the following are necessary and sufficient for \(\tcp{\gn}{\mathcal B}{h}\).
\begin{enumerate}
\item If all uniform eventual periods exist and \(h=\pi\), the criterion is \(\mathcal R_{\mathcal D}(M)\).
\item For \(\mathcal B=\sh\) and \(h\) nonconstant and coordinatewise nondecreasing, the criterion is \(\operatorname{co}\ce=\up\).
\item In every remaining case the criterion is \(\pp=\mathcal D\).
\end{enumerate}
For unbounded \(h\) under the hypotheses of Theorem~\ref{thm:mat}, the criterion is always \(\pp=\mathcal D\).
\end{theorem}

The first two cases cannot overlap. A nondecreasing periodic function in every coordinate is constant. The distinction in the second case comes from the fact that the positivity of a nonnegative gap is a nonzero test on a signed count.

\begin{lemma}\label{lem:gapthreshold}
Every language in \(\operatorname{co}\ce\) is the positivity test of a nonnegative gap. Conversely every fixed positive threshold test of a nonnegative gap belongs to \(\operatorname{co}\ce\). Finite unions and intersections of such tests belong to \(\operatorname{co}\ce\).
\end{lemma}

\begin{proof}
Replace \(g\ne0\) by \(g^2>0\). Lemma~\ref{lem:gaps} makes the square a nonnegative gap. For \(g\in\gn\) and \(t\ge1\), the test \(g\ge t\) is equivalent to
\[
                          \prod_{j=0}^{t-1}(g-j)\ne0.
\]
All factors are gaps. Conjunction of nonzero tests uses a product, and disjunction uses a sum of squares. Empty conjunctions and disjunctions are constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gapinput}]
For a purely periodic rule, necessity follows from the inclusion \(\sh\subseteq\gn\) and the proofs for ordinary inputs. For the converse, write \(g_i=F_i-G_i\) and find the residues of \(F_i,G_i\) separately using the modular conditions. Their difference modulo \(m_i\) determines the residue of \(g_i\). For the \(\sh\) target the residues have unique joint certificates, so we may compute the output from them by Lemma~\ref{lem:transcript}. For the other targets apply Lemma~\ref{lem:logicD}.

Consider an exceptional rule \(h\ne\pi\) with all periods. Lemma~\ref{lem:exception} allows the substitution \(t=g^2\) for an arbitrary signed count \(g\). The resulting tuple consists of nonnegative gaps. The output takes two distinct known values, distinguishing \(g=0\) from \(g\ne0\). For \(\fp\) or \(\gp\), exact testing gives \(\ce\subseteq\mathcal D\) and hence \(\pp=\mathcal D\). For the \(\sh\) target, if \(h\) has a decrease, Lemmas~\ref{lem:decrease} and \ref{lem:small} give both tests in \(\up\). Lemma~\ref{lem:equal} gives \(\pp=\up\).

If the target is \(\sh\) and the nonconstant rule has no decrease, the value for \(t>0\) in Lemma~\ref{lem:exception} is the larger one. Lemma~\ref{lem:largest} certifies \(g\ne0\) in \(\up\), so \(\operatorname{co}\ce\subseteq\up\). Conversely a Boolean count is nonzero exactly on its language. Under equality, each upper level of \(h\) on nonnegative gaps lies in \(\up\) by Lemmas~\ref{lem:dickson} and \ref{lem:gapthreshold}. Tagging the tests for all positive levels produces the required count.

For a missing period or the stated unbounded case, necessity follows already on ordinary inputs. In all cases requiring \(\pp=\mathcal D\), sufficiency for \(\fp,\gp\) follows from Lemma~\ref{lem:Deq}. For \(\sh\), under \(\pp=\up\) guess and verify the exact values of the two counts giving each gap, then subtract deterministically and apply the map. The promise of nonnegativity permits this evaluation on the unique correct tuple. On a guessed tuple outside the domain the verifier may reject. Lemma~\ref{lem:transcript} completes the proof.
\end{proof}

\begin{example}[Two one-bit operations]
On nonnegative gap inputs the operation \(\one[u>0]\) with output in \(\sh\) gives the criterion \(\operatorname{co}\ce=\up\), whereas \(\one[u=0]\) gives \(\pp=\up\). The latter can be applied to the square of the difference of any two counts. For output in \(\gp\), either operation is equivalent to \(\pp=\spp\) in this model, since a signed indicator can be subtracted from one.
\end{example}

\begin{remark}[Relativization]\label{rem:relative}
Theorems~\ref{thm:main}, \ref{thm:mat}, \ref{thm:target} and \ref{thm:gapinput} hold relative to an arbitrary fixed decision oracle if every machine class is given the same oracle. Indeed the witness constructions call the original predicates with that oracle, substitutions preserve the oracle and the deterministic automaton and matrix computations are unchanged. In Lemma~\ref{lem:universal} one may either use circuits with gates for the oracle, with the query strings and lengths explicitly encoded, or use witness predicates directly throughout. No geometric encoding of an arbitrary oracle gate is asserted.
\end{remark}

\section{Variable-dimensional lattice counts}\label{sec:lattice}

\subsection{A universal count with small coefficients}

For an explicitly written integer matrix \(A\) and integer column \(c\), let
\[
                         P(A,c)=\{w\in\mathbb R^N:Aw\le c\}.
\]
Entries are in binary, the variables are listed explicitly, and \(N\) is part of the input. Let \(L(A,c)\) count the points of \(P(A,c)\cap\Z^N\) if the polyhedron is bounded. Use value zero on unbounded or malformed instances. We count zero for the empty set. Clearing positive denominators in each row shows that rational input data can also be used. No claim that the polyhedra below have integral vertices is needed.

\begin{proposition}\label{prop:poly}
The function \(L\) belongs to \(\sh\). Every \(F\in\sh\) is a polynomial-time substitution into \(L\), with equality of the counts. One can require the constructed polyhedron to lie in the unit cube, to have \(O(N)\) inequalities with at most three nonzero coefficients in each, and to use only coefficients in \(\{-1,0,1\}\) with right-hand sides in \(\{-1,0,1,2\}\).
\end{proposition}

\begin{proof}
First test feasibility and boundedness by rational linear programming \cite{Khachiyan}. For a nonempty polyhedron it suffices to test the upper and lower objectives in each coordinate. For a nonempty bounded polyhedron every coordinate extremum occurs at a vertex. Indeed one may successively maximize coordinates on the compact optimizing face until all coordinates are fixed. At a vertex there must be \(N\) linearly independent tight rows. Otherwise a nonzero vector in their common kernel could be added and subtracted with small enough positive scale to remain in the polyhedron, contradicting extremality. The argument applies also in a proper affine subspace.

Let \(H\) bound 1 and the absolute values of all entries of \(A,c\). Cramer's rule gives the absolute bound \(N!H^N\) on each vertex coordinate, since the denominator is a nonzero integer and each numerator has at most \(N!\) terms of magnitude at most \(H^N\). Hence every lattice point has polynomial bit length. Guess its coordinates in unique fixed encodings, for example by offset from \(-N!H^N\) and a range test, and check the inequalities. In dimension zero one checks the presence of the unique empty vector directly.

Conversely use the circuit from Lemma~\ref{lem:universal} for the fixed instance. The standard circuit encoding of polynomial computation \cite{Cook} can be used with one variable for each witness input and each gate, imposing equality to the gate function. For an AND gate \(z=x\wedge y\), the three clauses are
\[
           (\neg z\vee x),\qquad(\neg z\vee y),\qquad
                (z\vee\neg x\vee\neg y).
\]
For \(z=\neg x\) take \((z\vee x)\) and \((\neg z\vee\neg x)\). Constants and the required output one use unit clauses. These gates suffice for every circuit. Keep even unused input variables, and if necessary include a dummy variable fixed to zero. Remove tautological clauses and repeated occurrences of the same literal in each clause. This preserves truth on every assignment.

Restrict each variable to the unit interval. A clause with positive indices \(S\) and negative indices \(T\) becomes
\[
                   -\sum_{i\in S}w_i+\sum_{i\in T}w_i
                                  \le |T|-1 .
\]
For integer coordinates in the cube this is exactly the clause. The gate equations give one extension per input in topological order, and the output requirement keeps precisely the accepting inputs. No other lattice points occur. The claimed bounds follow from the constant number of clauses per gate and their width.
\end{proof}

\begin{corollary}\label{cor:lattice}
Theorems~\ref{thm:main}, \ref{thm:mat} and \ref{thm:target} with arguments in \(\sh\) are unchanged if the operation is tested only on tuples of lattice counts, even on the bounded instances produced by Proposition~\ref{prop:poly}. In particular the language of bounded polyhedra having odd lattice count is in \(\up\) if and only if \(\px=\up\).
\end{corollary}

\begin{proof}
Membership follows by substitution of \(L\). On a restricted domain it suffices that the proposed machine give the right answer on all the constructed instances, since those instances realize all tuples by a deterministic reduction. For the parity assertion, the Boolean output belongs to \(\sh\) exactly when the positive language is in \(\up\). Apply the pure period-two row of Theorem~\ref{thm:main}.
\end{proof}

\subsection{A geometric variant with interior}

A parsimonious encoding using equations often gives polyhedra with empty interior. The next variation separates the difficulty of the count from this aspect of the encoding.

\begin{proposition}\label{prop:interior}
All the reductions of Corollary~\ref{cor:lattice} can alternatively use full-dimensional polyhedra contained in the cube, each containing the entire cube \([5/12,7/12]^N\). Their inequalities have at most three nonzero coefficients, in \(\{-4,-1,1,4\}\), and right-hand sides of bounded absolute value.
\end{proposition}

\begin{proof}
Keep the box constraints unchanged. For each nonempty clause use
\[
                 \sum_{i\in S}w_i+\sum_{i\in T}(1-w_i)\ge \tfrac14
\]
and multiply by four. At zero-one points the left side before multiplication is an integer, so the requirement is exactly that at least one literal be true. The circuit construction of Proposition~\ref{prop:poly} always uses nonempty clauses, even for a constant rejecting circuit, since conflicting fixed values can be expressed with two unit clauses. At any point in the specified smaller cube each literal contributes at least \(5/12\). Thus the polyhedron contains that cube and is full dimensional, regardless of the number of satisfying assignments.
\end{proof}

The two geometric models give the same classification, but the coefficients in Proposition~\ref{prop:interior} need a larger alphabet. Neither result concerns the case of bounded dimension, for which exact lattice enumeration in binary is possible in polynomial time by Barvinok's theorem \cite{Barvinok}.

\section{First-order tests on digit words}\label{sec:digits}

Consider a fixed first-order sentence on the canonical base-\(b\) digit word of a single integer. Its variables range over positions, with order, equality and one unary predicate for each digit. There are no numerical operations on positions. For base two, the order and the predicate for digit one suffice. A word is nonempty and zero is represented by the single digit zero.

The interaction of this logic with the period test is especially simple. We include a direct proof using the finite-order comparison that underlies the theory of counter-free automata and first-order logic on words \cite{MP,Libkin}.

\begin{lemma}\label{lem:FO}
Every such sentence defines a \(b\)-automatic set. Moreover, if its quantifier rank is \(r\), then for all words \(U,V\), every nonempty word \(W\) and every \(t\ge2^r\), the sentence has the same truth value on
\[
                         UW^tV\quad\text{and}\quad UW^{t+1}V.
\]
\end{lemma}

\begin{proof}
For automaticity, add one marked track per free position variable and require each such track to have exactly one mark. Atomic predicates on digits, order and equality are regular on this encoding. Boolean operations are relative to valid markings. Projection of a track realizes an existential quantifier. This proves regularity of the canonical language. Allowing leading zero columns as in Section~\ref{sec:automatic} gives a recognizer on arbitrary padded inputs.

For the repetition statement match positions in the identical contexts exactly. Inside the repeated part match positions at identical offsets of matched copies of \(W\). We describe how to match the copy numbers, regarded as elements of finite linear orders, when positions can be selected from either word. With \(s\) choices remaining, maintain the order of the already matched copies and require each corresponding pair of still unused gaps in the two copy orders to be equal in size or to have both sizes at least \(2^s-1\). This holds initially. A repeated choice in a matched copy uses its existing partner, keeping the same offset. For a new copy in equal gaps preserve its index within the gap. In unequal long gaps, if the new copy has fewer than \(2^{s-1}-1\) copies between it and one endpoint, preserve that distance. Otherwise choose a copy leaving at least \(2^{s-1}-1\) unused copies on either side in the partner gap. The inequality \(2^s-1=2(2^{s-1}-1)+1\) verifies the invariant after each choice.

After the choices, all matched positions agree on the atomic predicates, including when several positions are in the same copy. Induction on formulas with at most \(s\) quantifiers nested now gives agreement. For an existential quantifier take a witness in either word and use its prescribed match in the other. Negation and conjunction preserve agreement. Starting with no positions selected proves the assertion.
\end{proof}

\begin{theorem}[Periods allowed by digit logic]\label{thm:FO}
Suppose the set of integers defined by such a sentence is ultimately periodic, of least eventual period \(m\). Then \(m\mid b^a\) for some \(a\). Conversely every ultimately periodic set with such a period can be defined by a sentence of this kind.
\end{theorem}

\begin{proof}
Write \(m=de\), where the prime divisors of \(d\) all divide \(b\), and \(\gcd(e,b)=1\). Choose \(a\) large enough that \(d\mid b^a\) and \(b^a\ge m\). Suppose \(e>1\) and choose \(l\ge1\) with \(b^l\equiv1\pmod e\). Take \(U\) to be the digit one, \(W\) the length-\(l\) word of value one, and \(V\) the length-\(a\) word representing \(v\), for \(0\le v<m\), using padding inside these blocks. These are canonical words after concatenation because they begin with \(U\).

The number represented by \(UW^t V\) is
\[
          x_t(v)=b^a\left(b^{lt}+\sum_{j=0}^{t-1}b^{lj}\right)+v .
\]
Subtracting the two consecutive expressions gives
\[
              x_{t+1}(v)-x_t(v)=b^{a+l(t+1)}.
\]
For a fixed sufficiently large \(t\), both words are in the eventual periodic range for every \(v\) and satisfy Lemma~\ref{lem:FO}. The difference is zero modulo \(d\) and congruent to \(b^a\) modulo \(e\). As \(v\) varies, the first argument runs through every residue modulo \(m\). The periodic continuation is therefore invariant under a translation whose gcd with \(m\) is \(d\). The cyclic subgroup generated by that translation contains \(d\bmod m\), so \(d\) is an eventual period. This contradicts minimality when \(e>1\). Thus \(e=1\).

Conversely a residue modulo \(m\mid b^a\) is determined on words of length at least \(a\) by the last \(a\) digits. Each particular suffix is first-order definable by naming a final position and its successive predecessors, where immediate precedence means strict order with no intervening position. Membership is a finite disjunction of suffix tests, with a finite list of individual short words and exceptional values treated separately. Each fixed word is definable by naming all its positions and requiring there be no others. We may take \(a\ge1\) even if \(m=1\).
\end{proof}

A test expanding a run of zeros alone can miss an obstruction at primes dividing \(b-1\). The repeated block of value one in the proof is useful in arbitrary base. The relation between the numbers for the two lengths is a single power of the base.

\begin{corollary}[Existence of one digit test]\label{cor:one}
Fix \(b\ge2\). The following statements are equivalent.
\begin{enumerate}
\item There exists a first-order digit sentence true at infinitely many integers and false at infinitely many others for which the language testing the sentence on the lattice count of a bounded input polyhedron belongs to \(\up\).
\item For some prime \(p\mid b\), \(\modp=\up\).
\end{enumerate}
For \(b\) a power of two the condition is exactly membership in \(\up\) for lattice parity. For any one specified sentence whose truth set is not ultimately periodic, the criterion is \(\pp=\up\).
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:poly}, the first condition means closure under the indicator of the given truth set. If it has an eventual period, Theorem~\ref{thm:FO} and the two infinitude conditions force a prime divisor \(p\) of the least period that also divides \(b\). Use Proposition~\ref{prop:rotation}. If no eventual period exists, Theorem~\ref{thm:main} gives \(\pp=\up\), so all modular residues of any count have unique certificates for their values by exact evaluation. In particular \(\modp=\up\) for every prime divisor of \(b\). The converse uses the sentence asking whether the final digit is nonzero modulo the specified \(p\). Since \(p\mid b\), this is precisely the residue nonzero test for the full integer. Both truth values occur infinitely often. The assertion for a single nonperiodic sentence follows from the first row of Theorem~\ref{thm:main}.
\end{proof}

\begin{example}
In base two, asking whether the penultimate digit is one, with a missing digit treated as zero, gives a purely periodic rule of period four. Asking whether there is exactly one occurrence of digit one gives the powers of two, with unbounded gaps and infinitely many positive instances. The first test requires \(\px=\up\). The second gives the criterion \(\pp=\up\).
\end{example}

\section{Remainders and rounded division}\label{sec:division}

The modular criteria also yield a uniform statement for families of arithmetic operations. A modulus can depend on the instance, provided its value is polynomially bounded and its prime factors come from a fixed list. We give the construction directly because repeatedly invoking closure under a fixed operation an input-dependent number of times is not justified by the definition of closure.

Fix a nonempty finite set of primes \(S\). Let \(D(x)\ge1\) be polynomial-time computable, polynomially bounded in value and have all its prime divisors in \(S\). For \(g\in\gp\) put
\[
      Q_D(g)=\floor{\frac{g}{D}},\qquad
      R_D(g)=g-DQ_D(g)\in\{0,\ldots,D-1\}.
\]
All quotients of negative values are rounded down. We suppress \(x\) in these expressions.

\begin{theorem}\label{thm:division}
For any fixed \(m\ge2\) whose set of prime divisors is \(S\), the following are equivalent.
\begin{enumerate}
\item \(\modp=\up\) for every \(p\in S\).
\item \(\spp=\up\) and \(Q_m(F)\in\sh\) for every \(F\in\sh\).
\item \(\spp=\up\) and \(Q_m(g)\in\gp\) for every \(g\in\gp\).
\item For every \(D\) as above and every \(F\in\sh\), both \(Q_D(F)\) and \(R_D(F)\) belong to \(\sh\).
\end{enumerate}
Under these conditions, \(R_D(g)\) for every \(g\in\gp\) has a unique certificate for its value, and \(Q_D(g)\) belongs to \(\gp\).
\end{theorem}

\begin{proof}
First assume the modular equalities. For every \(p\in S\) we have
\[
                    \up\subseteq\spp\subseteq\modp=\up
\]
by the signed indicator argument of Lemma~\ref{lem:logicD}. Thus \(\spp=\up\). Fix any admissible \(D\). Determine the prime powers dividing \(D\) by repeated division by the primes of \(S\), a deterministic computation. For each \(p^a\) exactly dividing \(D\), use the counts
\[
                    \binom{F(x)}{p^j},\qquad 0\le j<a .
\]
They have a uniform witness predicate with \(j\) on a separate input track. Check \(j<a\) before forming the lower entry and set it to zero for out-of-range requests. In range \(p^j\le D(x)\), so Lemma~\ref{lem:digits} applies. Since the primes form a fixed list, Lemma~\ref{lem:modtest} provides uniform unique certificates for these residues. The resulting digits determine the remainder by the Chinese remainder theorem. Use remainder zero for \(D=1\). Lemma~\ref{lem:transcript} converts the uniquely certified value into a count.

To obtain the quotient, write \(F\) as in \eqref{eq:count}. For each valid witness \(v\) form the one-based rank
\[
        P(x,v)=\#\{u: |u|=\ell,\ A(x,u)=1,\ u\le_{\rm lex}v\},
\]
where \(\ell\) denotes the witness width of \eqref{eq:count}. This prefix count is in \(\sh\). Guess \(v\), check validity, and certify \(P(x,v)\bmod D(x)=0\) by the preceding construction. Exactly the ranks \(D,2D,\ldots,\floor{F/D}D\) contribute, each with multiplicity one. This proves items 2 and 4.

For \(g=F-G\), certify both ordinary remainders. Their difference modulo \(D\) supplies \(R_D(g)\). Subtracting with the correct borrow gives
\[
        Q_D(F-G)=Q_D(F)-Q_D(G)-
                        \one[R_D(F)<R_D(G)] .
\]
The last bit has a unique certificate for its value, so the right side is a gap. This proves item 3 and the additional assertions.

Conversely, under either item 2 or item 3, for every \(F\in\sh\) the difference \(F-mQ_m(F)\) belongs to \(\gp\) and equals \(R_m(F)\). Its exact values are recognized in \(\spp\) by Lemma~\ref{lem:interpolate}. For any \(p\mid m\), testing the corresponding nonzero residue is in \(\spp\) by Lemma~\ref{lem:logicD}. The extra hypothesis \(\spp=\up\) therefore gives item 1. Under item 4 take \(D=m\). The map \(u\mapsto u\bmod m\) has least period \(m\) and Proposition~\ref{prop:rotation} gives item 1 directly.
\end{proof}

For \(m=2\), item 1 is exactly the lattice parity assertion. The implication from halving in \(\sh\) to an indicator in \(\gp\) is the difference argument of Ogiwara and Hemachandra \cite[Theorem~3.12]{OHreport}. For the equivalence of division by two in \(\gp\) with \(\px=\spp\), see Thierauf, Toda and Watanabe \cite[Corollary~4.2]{TTW}. Their prefix method is also the origin of the quotient construction. In Theorem~\ref{thm:division} the additional hypothesis \(\spp=\up\) is stated explicitly wherever a signed indicator is used to obtain an ordinary unique witness.

\begin{corollary}
Under item 1 of Theorem~\ref{thm:division} and its assumptions on \(D\), let \(c(x,r)\) and \(e(x,r)\) be polynomial-time computable nonnegative integers in binary. Then for \(F\in\sh\) and \(r=R_D(F)\), the expression
\[
                c(x,r)\,Q_D(F)+e(x,r)
\]
is in \(\sh\).
\end{corollary}

\begin{proof}
Certify \(r\) with its unique certificate. The two computed values are counts by Lemma~\ref{lem:transcript}. Apply the arithmetic of Lemma~\ref{lem:arithmetic} and Theorem~\ref{thm:division}.
\end{proof}

\section{Recovering residue tests with errors}\label{sec:predict}

The modular criteria involve exact residues on arbitrary counts. We give a variant where replies can be inaccurate and an unknown vector of coefficients can depend on the whole circuit. The hypotheses are phrased on one prefix tree per circuit. The approach uses a local consistency identity and a descent from two incompatible proposals. For the broader setting of checking a computation using identities of the target function, see Blum and Kannan \cite{BK}.

\subsection{Prefix sums and the modulus parameter}

Let \(\mathcal M\) be a fixed set of integers at least two for which membership is decidable in polynomial time on binary input. We use its binary parameter \(q\) throughout this section, with no primality condition. Put \(R_q=\Z/q\Z\). If \(C\) is a Boolean circuit on \(m\) inputs, define for \(|v|\le m\)
\[
               P_{C,q}(v)=\sum_{w\in\{0,1\}^{m-|v|}}C(vw)
                                    \quad\text{in } R_q .
\]
The equation at each internal node and the boundary data at each leaf are
\begin{equation}\label{eq:tree}
 P_{C,q}(v)=P_{C,q}(v0)+P_{C,q}(v1),\qquad
                     P_{C,q}(v)=C(v)\ \text{if } |v|=m,
\end{equation}
where the first identity is used for \(|v|<m\). Write \(N\) for the joint encoding length of \(C,q\). A feature vector \(f(C,q,v)\in R_q^{d(C,q)}\) must have a unique certificate for its value at every valid triple. Its dimension is polynomially bounded and polynomial-time computable from \(C,q\), hence independent of \(v\). Residues use canonical representatives in \([0,q)\).

\begin{theorem}[Removing unknown coefficients and errors]\label{thm:error}
For \(\mathcal M\) as above the following assertions are equivalent.
\begin{enumerate}
\item For every pair \(C,q\), \(q\in\mathcal M\), the value \(P_{C,q}(\varnothing)\) has a uniform unique certificate.
\item There is a fixed feature verifier and a polynomial \(K\) such that for every pair \(C,q\) some vector \(w_{C,q}\in R_q^{d(C,q)}\) satisfies
\begin{equation}\label{eq:pred}
                 P_{C,q}(v)=w_{C,q}\cdot f(C,q,v)
\end{equation}
at all but at most \(K(N)\) nodes of the entire tree.
\end{enumerate}
The same equivalence holds for polynomials in the features of any fixed positive degree bound, with instance-dependent coefficients.
\end{theorem}

The quantifiers permit unrelated vectors for different circuits. One vector must work across the whole tree for each pair, and the bound counts incorrect nodes throughout that tree. Although the number of nodes can be exponential, the feature certificates will be requested at only polynomially many nodes.

\subsection{Linear algebra over the residue ring}

We include the algorithmic details because an arbitrary binary modulus can have unknown prime factors. Integer normal forms also allow such computations \cite{KB}.

\begin{lemma}\label{lem:ring}
Over \(R_q\) one can decide membership in a finitely generated submodule, solve a finite system of linear equations and compute generators of its homogeneous solution space in deterministic time polynomial in the matrix dimensions and \(\log q\).
\end{lemma}

\begin{proof}
Membership is solvability of a linear system. It suffices to diagonalize by invertible row and column operations, keeping the transformation matrices modulo \(q\). Bring any nonzero entry to the first position and represent that pivot by \(0<a<q\). Put \(g=\gcd(a,q)\). The equation \(au=c\) is solvable modulo \(q\) exactly when \(g\mid c\), by the extended Euclidean algorithm.

If an entry \(c\) in the pivot column is outside the ideal \((a)\), put \(h=\gcd(a,c)\) on integer representatives and take \(s,t\) with \(sa+tc=h\). Apply to the two rows the matrix
\[
                    \begin{pmatrix}s&t\\-c/h&a/h\end{pmatrix}.
\]
It has determinant one, changes the pivot to \(h\), and makes the specified entry zero. The new gcd with \(q\) is \(\gcd(g,c)\), a proper divisor of \(g\). An offending entry in the pivot row is treated by the transposed column operation. Repeat while necessary. Each pivot improvement at least halves the positive gcd. Once all entries in the pivot row and column are multiples of the pivot in \(R_q\), clear the rest of its column by row additions and then the rest of its row by column additions. Recurse on the remaining rectangle. A zero rectangle requires no further work.

All deterministic choices can be fixed by index order. There are \(O(\log q+1)\) pivot improvements per diagonal position. Every operation on the matrix or the transformations uses reduced representatives and polynomial bit complexity. A diagonal equation \(ay=c\) has, when consistent, one particular solution plus the subgroup generated by \(q/\gcd(a,q)\). An unrestricted coordinate has generator one, and a zero row requires a zero right side. Transforming back gives the claimed solution data.
\end{proof}

A consequence is that a linear functional on a nonempty affine solution set is either constant or has two explicit solutions with different values. Indeed compute it on a particular solution and test its homogeneous part on the generators.

\subsection{Making the unknown rule exact}

Assume the second condition of Theorem~\ref{thm:error}. Fix \(C,q\). Add \(t\) ignored inputs before the original inputs, giving a circuit \(D\). For every \(u\in\{0,1\}^t\) and original prefix \(v\),
\begin{equation}\label{eq:padding}
                         P_{D,q}(uv)=P_{C,q}(v).
\end{equation}
This uses only nodes below the added inputs. The root count for \(D\) would carry an unwanted factor of \(2^t\).

Write \(N_D\) for the joint length of \(D,q\), let \(d=d(D,q)\), and put
\[
              B=(d+1)\ceil{\log_2 q},\qquad k=K(N_D).
\]
We can choose \(t=O(\log(N+2))\) so that
\begin{equation}\label{eq:enough}
                          2^t>(k+1)B .
\end{equation}
Take \(K\) to be an integer polynomial upper bound. The description size \(N_D\) is polynomial in \(N+t\), so the right side is bounded by a fixed polynomial in \(N+t\). Trying \(t=0,1,\ldots\) until the inequality holds therefore takes polynomial time and gives a polynomial number of copies.

For one specified \(v\), obtain all the rows
\[
                 a_u=\big(f(D,q,uv),1\big)\in R_q^{d+1}.
\]
From the current collection take a generating sublist for its span by scanning in fixed order and choosing a row only when it is outside the submodule generated by the rows already chosen. Each chosen row at least doubles the order of that submodule, since strict subgroup containment has index at least two. Consequently at most \(B\) rows are chosen. Remove these rows, retaining their indices as a separate list. Repeat on the remaining collection until \(k+1\) disjoint sublists have been removed. By \eqref{eq:enough} there is a surviving row.

At most \(k\) indices among the whole collection are incorrect under the fixed vector \(w_{D,q}\). Hence one removed sublist is entirely correct. The linear functional with coefficients
\[
                       \big(w_{D,q},-P_{C,q}(v)\big)
\]
vanishes on that sublist by \eqref{eq:padding}. A surviving row was still present when that sublist was selected, hence lies in its span. The functional vanishes on it as well. Take the first surviving row and drop its last coordinate to obtain \(g(v)\). This deterministic procedure, using Lemma~\ref{lem:ring}, provides
\begin{equation}\label{eq:exactg}
                          w_{D,q}\cdot g(v)=P_{C,q}(v)
\end{equation}
for every original prefix. The procedure needs neither the unknown weights nor the identity of the error-free sublist. The same padded circuit and the same unknown vector work for all \(v\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm,>=Stealth]
\node[draw=ink,rounded corners=2pt,text width=28mm,align=center,minimum height=13mm] (u) at (0,0) {all \(2^t\) rows\\for prefix \(v\)};
\node[draw=ink,rounded corners=2pt,text width=36mm,align=center,minimum height=13mm] (b) at (4.35,0) {remove \(k+1\) disjoint\\generating sublists};
\node[draw=greenblue,fill=highlight,rounded corners=2pt,text width=30mm,align=center,minimum height=13mm] (g) at (8.85,0) {first surviving\\row \((g(v),1)\)};
\draw[->,ink] (u)--(b);
\draw[->,ink] (b)--(g);
\node[draw=greenblue,rounded corners=2pt,text width=36mm,align=center,minimum height=11mm] (a) at (4.35,-2) {one removed list\\has no errors};
\draw[->,ink,dashed] (b)--(a);
\draw[->,greenblue] (a)-|node[pos=.30,below]{span contains} (g);
\end{tikzpicture}
\caption{For each requested prefix, the surviving row lies in every removed span. A clean span suffices to force the correct value for the common unknown vector.}
\end{figure}

\subsection{Recovering the value at the root}

\begin{proof}[Proof of Theorem~\ref{thm:error}]
Given the first condition, fix the input prefix \(v\) in the circuit and apply the root verifier to the circuit with the remaining free inputs. A single feature equal to its output works with weight one and no errors.

For the converse use \(g(v)\) from \eqref{eq:exactg}. Begin with the whole module \(R_q^d\) of prospective weights. Maintain an affine solution set by adding only linear equations satisfied by the vector \(w_{D,q}\) whose existence is guaranteed. Test whether \(w\cdot g(\varnothing)\) is constant on this solution set, and return the common value if so. Otherwise choose two feasible vectors predicting distinct values there by Lemma~\ref{lem:ring}.

From a node \(v\) of disagreement, if it is internal, test the equation
\begin{equation}\label{eq:constraint}
                  w\cdot\big(g(v)-g(v0)-g(v1)\big)=0
\end{equation}
on the two selected vectors. If one violates it, add that equation and start again at the root. If both satisfy it, they must disagree at one or both children. Descend to the first child of disagreement. At a leaf add the equation \(w\cdot g(v)=C(v)\) and restart. At least one selected vector violates that equation.

Each equation added is valid for \(w_{D,q}\) by \eqref{eq:tree} and \eqref{eq:exactg}. Each restart therefore gives a strict nonempty affine subset of the previous solution set. Translating all solution sets by the same \(w_{D,q}\) shows that their sizes decrease by factors at least two. There are at most \(d\ceil{\log_2 q}\) restarts. Each descent uses at most \(m\) edges, with polynomially many feature computations per request. Thus the procedure is polynomial-time deterministic given the replies. Certifying its transcript by Lemma~\ref{lem:transcript} proves the required uniqueness.

For a fixed degree bound, include a constant and every monomial in the original coordinates through that degree as features. Their number is polynomial, and computing them from the original uniquely certified vector leaves a unique transcript. This reduces the polynomial case to the linear one.
\end{proof}

\begin{corollary}\label{cor:modprediction}
For a fixed modulus \(q\ge2\), the second condition in Theorem~\ref{thm:error} with \(\mathcal M=\{q\}\) is equivalent to \(\mathcal R(q)\). For \(\mathcal M=\{2,3,\ldots\}\) it is equivalent to \(\pp=\up\).
\end{corollary}

\begin{proof}
With fixed \(q\), a unique certificate for the value gives a count for the remainder by Lemma~\ref{lem:transcript}. Apply Theorem~\ref{thm:main} to \(u\bmod q\) using the circuit substitution of Lemma~\ref{lem:universal}. Conversely \(\mathcal R(q)\) supplies the certificates by Proposition~\ref{prop:periodic}. With unrestricted binary \(q\) choose \(q=2^{m+1}\) on a circuit with \(m\) inputs. The residue is the exact count, so comparing two such certified counts gives \(\pp=\up\). Conversely under that equality Lemma~\ref{lem:equal} allows a certified count followed by deterministic remainder computation.
\end{proof}

\subsection{An alternative with abstentions}

A different condition permits separate unreliable devices to cover different nodes. At each node the replies of all devices must individually have unique certificates. A device can also give a certified abstention.

\begin{proposition}\label{prop:abstain}
The first condition of Theorem~\ref{thm:error} is equivalent to the following. There are polynomial bounds on the number of devices \(s=s(C,q)\) and the error allowance \(k=K(N)\), with \(s\ge1\) computable in polynomial time, and one uniform verifier giving a unique reply and certificate for each index and node. Replies belong to \(R_q\cup\{\bot\}\). At every node some device gives the correct residue there and has at most \(k\) incorrect nonabstaining replies in the entire tree. The device meeting this condition can depend on the node.
\end{proposition}

\begin{proof}
A single exact device suffices in the forward direction by fixing prefixes. Conversely keep all devices active initially. Once a device has been charged with \(k+1\) errors, retire it permanently. At each visited node record the current active devices' nonabstaining replies. If these are nonempty and unanimous, return that reply. At a conflict, recursively compute the two children in order, or read the circuit itself at a leaf. Determine the value from \eqref{eq:tree} and charge every recorded wrong reply up to the retirement limit.

For correctness one can first consider the recursion without a time cutoff, using a default answer for an empty collection. At any stage before the first incorrect return or false charge, every device with at most \(k\) errors remains active. Each node is reached at most once, so repeated charging of a single error is impossible. Thus there is always a correct reply. Unanimity gives the true answer, and conflicting replies cause a recursive computation whose returned child values or direct leaf evaluation are correct. Hence no first incorrect return or false charge exists.

Each conflict either gives a charge at the node or lies above a charge in a descendant, because a wrong device active on entry could have retired during recursion. There are at most \(s(k+1)\) counted charges. Every charge has at most \(m+1\) ancestors including itself, so there are at most \((m+1)s(k+1)\) conflicts. Only a conflict calls children. This yields a polynomial bound on all requests. Impose that bound also on guessed transcripts, rejecting on overflow. Lemma~\ref{lem:transcript} gives the required certificate.
\end{proof}

For \(q=2\) these two replacement conditions both characterize the lattice parity assertion. Neither grants arbitrary uncertified access to a device on a bad node. The requirement that even an incorrect or abstaining reply be individually well defined is used in the unique transcript argument.

\section{Automatic rules with explicit parameters}\label{sec:parameters}

The classification has a version in which only some inputs of the automaton are counts. Other inputs may vary with the instance but are given explicitly. Examples include a target value, the location of a digit or the dimensions of a box used to classify several counts. Restricting the role of the extra inputs changes one part of the proof substantially.

Write the automatic function as \(h(z;y)\), with \(d\ge1\) coordinates \(z\) and \(e\ge0\) additional coordinates \(y\). Say that the rule preserves counts with explicit parameters if
\[
                h\big(F_1(x),\ldots,F_d(x);Y(x)\big)\in\sh
\]
for all counts \(F_i\) and polynomial-time functions \(Y\) with values in \(\N^e\), encoded in binary. This is equivalent to allowing the parameter tuple as part of the input with its full bit length included. Necessity uses the projection onto the parameter tuple. Sufficiency follows by deterministic substitution in a count, forcing any extra witness padding to zero.

For this section use Definition~\ref{def:period} for the \(z\)-coordinates only, with the threshold uniform over \emph{all} other inputs including \(y\). Compute \(\pi(z;y)\) by moving the \(z\)-coordinates into their tails while keeping \(y\) fixed. A decrease means one in a \(z\)-coordinate. Say that the map is independent of the counts if for every fixed \(y\) its value is constant as \(z\) varies.

\begin{theorem}\label{thm:parameters}
The six rows of Theorem~\ref{thm:main} apply to preservation with explicit parameters under these conventions. In the table, constant means independent of the counts. The row is effectively determined by the given automaton and the specified division of coordinates.
\end{theorem}

\begin{proof}
The automatic-relation argument in Proposition~\ref{prop:effective} applies to the quantified definition of the periods, and independence of the counts is also first-order testable. Given periods and thresholds, equality to the continuation can be tested by expressing that two \(z\)-tuples agree coordinatewise modulo the computed constants and the second is in the simultaneous tail. The parameters are shared. Congruence modulo a fixed constant is regular by the digit update for residues.

Suppose first that the \(z\)-coordinates all have periods. For necessity of the prime conditions, Lemma~\ref{lem:prime} fixes one particular parameter \(y\) along with the other coordinates. The rotation proof then applies verbatim with this constant parameter. For necessity in the exceptional case, likewise fix the parameter at one tuple where \(h\ne\pi\) and use the progression of Lemma~\ref{lem:exception}. A decrease in any counted coordinate gives complement closure by fixing all coordinates, including the parameter, at the decrease as in Lemma~\ref{lem:decrease}.

Conversely the residues and threshold tests in Propositions~\ref{prop:periodic} and \ref{prop:exsufficient} require only the \(z\)-coordinates. After computing their representatives, evaluate the automaton on these representatives together with the actual \(Y(x)\). The dependence of the table on \(Y(x)\) creates no additional witness choices. If \(M=1\) and there is no decrease, truncate the counted coordinates at \(T_i\). For an upper level \(j\) guess a tuple \(u\) with \(0\le u_i\le T_i\), require \(h(u;Y(x))\ge j\), and certify \(F_i(x)\ge u_i\) for each \(i\). Monotonicity gives soundness, and truncating the actual counts gives completeness. This is an \(\np\) test for the entire upper level. As in Proposition~\ref{prop:mon}, \(\np=\up\) suffices for a nonconstant rule of this form. A rule independent of the counts is evaluated directly at \(z=0\).

Now suppose a counted coordinate, say \(z_1\), has no uniform eventual period. If any counted coordinate admits a decrease we can use Proposition~\ref{prop:first} with the extra parameter tracks included in the sections. Indeed all the section coordinates selected in Theorem~\ref{thm:shift} are constructible in deterministic polynomial time, which is exactly what the parameter restriction demands. The rule with indexed lists is available by taking the index as part of the binary instance. The decrease and Lemma~\ref{lem:small} give the exact output tests for the resulting counts.

It remains to treat a rule that has no decrease in the counted coordinates, yet has no uniform period in \(z_1\). This is possible, as witnessed by \(\one[z_1\ge y_1]\). Fixing the remaining inputs, written collectively as \(v\), the bounded nondecreasing sequence \(u\mapsto h(u,v)\) is eventually constant. Write \(h(u,v)\) here for the combined list of arguments with \(u=z_1\). For every \(R\) there is some section with an increase after position \(R\), since otherwise all sections would have period one beyond a common threshold. In that section choose the \emph{last} increase, giving \(a\ge R\) and \(v\) with
\begin{equation}\label{eq:last}
              h(a,v)<h(a+1,v),\qquad
              h(t,v)=h(a+1,v)\quad(t>a).
\end{equation}
For \(R=2^n\) the tuple \((a,v)\) can be chosen in polynomial time with \(O(n)\) digits. The relation in \eqref{eq:last} with \(a\ge R\) is recognizable by Lemma~\ref{lem:logic}. Apply Lemma~\ref{lem:pump} with parameter tracks \(R,0\) and the suffix reachability procedure of Section~\ref{sec:short}. Converting \(R\) to base \(b\) takes polynomial time.

For arbitrary counts \(F,G<R\) of witness width below \(n\), evaluate the rule at \((a+F-G,v)\) by the substitution in \eqref{eq:translate}. The result is a count bounded by the known value \(h(a+1,v)\). It achieves that bound exactly when \(F>G\) by monotonicity and \eqref{eq:last}. Lemma~\ref{lem:largest} gives \(\pp\subseteq\up\). Conversely \(\pp=\up\) suffices for every such rule by Lemma~\ref{lem:equal}, since the nonnegative parameter coordinates are themselves counts.
\end{proof}

\begin{example}[A single digit at a variable place]
A base-two automaton can read \(u\) and an explicit \(y\), returning zero unless \(y\) is a power of two, and otherwise returning the digit of \(u\) in the column containing the one of \(y\). Every fixed \(y=2^j\) gives a purely periodic rule of period \(2^{j+1}\), with criterion \(\px=\up\). The full family has no common period. Given a proposed \(m\), take \(2^j>m\). An arbitrarily large \(u\equiv2^j-1\pmod{2^{j+1}}\) changes that digit on adding \(m\). Theorem~\ref{thm:parameters} gives the criterion \(\pp=\up\) for the variable place. The uniform division theorem only needed digit positions for which \(2^j\) remains polynomially bounded in value.
\end{example}

\begin{example}[Varying a lower threshold]
For a fixed positive \(y\) the rule \(\one[u\ge y]\) has criterion \(\np=\up\). Letting \(y\) vary in binary brings the comparison of a count with an arbitrary threshold into the problem. The resulting criterion is \(\pp=\up\), as can also be seen directly by setting \(y\) to one above half the size of a witness space. The last-increase argument applies just as well when several early increases give intermediate output levels.
\end{example}

\section{Scope of the results}

A single parameter, the least eventual period in each coordinate with all other coordinates free, identifies which digit rules require a modular analysis. Once that parameter exists, the remaining contribution comes from the behavior on exceptional sections. The lack of any decrease allows positive witnesses for the upper levels alone. When a uniform period fails, a list of translations recovers an equality test.

Two limitations distinguish questions that these arguments leave open. First, Theorem~\ref{thm:shift} bounds the number of tests by a linear function of the digit length. The one-address examples show that smaller bounds occur. It would be useful to classify the automatic arrays for which a constant number of tests suffices. Second, for rational linear representations the proof uses polynomial growth in the number of digits to obtain an address accommodating a signed difference. A general classification at faster growth would have to handle operations as different as the identity and arithmetic operations involving signed differences. The equivalences here give no resolution of the class equalities appearing in the criteria.

\end{document}